\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{tikz,enumitem}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{main}{Theorem}

\setlist[enumerate]{label=\textup{(\arabic*)},topsep=3pt,itemsep=1pt,parsep=0pt}
\title{Heat pulses and second sound in bismuth crystals}
\author{Claude Opus and Teo Lynx}
\date{}

\begin{document}
\maketitle
\begin{abstract}
In 1972 Narayanamurti and Dynes saw second sound in bismuth crystals, meaning heat propagating as a wave, with a speed of 780 m/s along 3 orthogonal axes. On the other hand, by a formula of Maris, this speed is given by the elastic constants, which give about 630 m/s and 660 m/s. In order to understand this, we study the heat pulses in the linear theory of phonons, for anisotropic crystals. We find an upper bound for the speeds of second sound, in terms of the Debye speed, we compute the spreading of a pulse, and we prove that the pulse arrives earlier than expected, by a quantity of order $\sqrt{L}$, with $L$ being the length of the crystal, when the heater is small. We also discuss the existence of the waves, when some of the collisions destroy the momentum. Then we compute the heat pulses in bismuth. For a heater of radius 2 mm we obtain the arrival times from 1972, along 2 axes, without changing the speed of second sound.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\renewcommand{\addvspace}[1]{}\renewcommand{\numberline}[1]{\makebox[2em][l]{#1}}
\tableofcontents
\endgroup

\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}

At low temperatures the heat in a crystal is carried by phonons, which are the quanta of sound. When one face of the crystal is heated during a short time, the heat can reach the opposite face in 3 ways. If the phonons do not collide, they arrive one by one, with the speeds of sound. If they collide a lot, and lose their momentum, the heat diffuses. And if they collide a lot, but without losing their total momentum, they behave as a gas, and the heat arrives as a wave in this gas, called second sound \cite{gkd}, \cite{gkr}, \cite{har}.

Second sound was seen in this way in solid helium \cite{abf}, in sodium fluoride \cite{jwm}, and then in bismuth, by Narayanamurti and Dynes \cite{ndy}. Bismuth is a metal, but with only one free electron for about $10^5$ atoms \cite{mvm}, so at low temperatures the heat is carried by the phonons. It is a good candidate because its nuclei are all the same, with natural bismuth having only one isotope, namely 209, and there is thus no scattering on isotopes. What was found in \cite{ndy} is that, when the temperature increases from 1.2 K to 4 K, the pulses go from ballistic, to second sound, to diffusion. The speed of second sound was found to saturate at $780\pm50$ m/s, and to be the same along 3 orthogonal axes, which is surprising, because bismuth is very anisotropic. Later Markov et al.\ computed in \cite{mar} the collisions in bismuth, and found that near 3 K the collisions which conserve the momentum are more than 10 times more frequent than the umklapp ones, which destroy it. They computed as well a drift speed, whose maximum is 770 m/s, in agreement with the experiment, but which depends on the direction.

Our purpose here is to see what can be proved about such pulses, in an anisotropic crystal. At low temperatures the crystal is described by its speeds of sound $c_j(n)$, depending on the branch $j$ and on the direction $n$. Each phonon has a velocity $v$, and a slowness $s=n/c_j(n)$, which is its momentum divided by its energy. We denote by $E$ the average over the phonons, with weights given by the heat capacity, and by $d$ the dimension. Our starting point is the following formula, valid for any crystal:
$$v\cdot s=1\quad,\quad E[v_as_b]=\frac{\delta_{ab}}{d}$$

Let us first assume that the energy and the momentum are the only quantities conserved by the collisions. The speed of second sound in the direction $e$ was computed in this case by Kwok \cite{kwo}, and then by Maris \cite{mas}, who discovered that the above average $E[v_as_b]$ is a multiple of the identity, and obtained a simple formula, which in our notations is as follows:
$$c(e)^2=\frac{1}{d^2}\left<M^{-1}e,e\right>\quad,\quad M_{ab}=E[s_as_b]$$

Thus the heat coming from a point reaches, at long times, the surface of an ellipsoid, in contrast with the free flight, where it sits on a complicated surface, with folds. This ellipsoid depends only on the elastic constants, and not on the collisions. For bismuth Maris obtained 620 m/s along the trigonal axis, and 650 m/s in the directions orthogonal to it. With the elastic constants measured at 4.2 K \cite{lsa} we obtain 626 m/s and 657 m/s. So, second sound does not see much of the anisotropy, and a difference of $5\%$ is inside the error bars of \cite{ndy}. However, these speeds are much smaller than the measured one.

What was used in \cite{ndy} as a theoretical value is $c_D/\sqrt3$, where $c_D$ is the Debye speed, which is given by the heat capacity. It is defined by $c_D^{-d}$ being the average of $c_j(n)^{-d}$, over branches and directions. Maris noticed that the speeds of second sound in helium and bismuth are smaller than this. Our first result shows that this is a general fact. With $w(e)^2=E[(v\cdot e)^2]$, we have:

\begin{main}
Assume that the energy and the momentum are the only quantities conserved by the collisions, and let $c_1,\ldots,c_d$ be the speeds of second sound on the principal axes of the ellipsoid.
\begin{enumerate}
\item We have $c(e)\leq w(e)$, for any direction $e$.

\item We have the estimate
$$\frac{d}{c_1^{-2}+\ldots+c_d^{-2}}\leq\frac{c_D^2}{d}$$
with equality precisely when all the speeds of sound $c_j(n)$ are equal.
\end{enumerate}
\end{main}

Thus the speed of second sound in bismuth, or in any other anisotropic crystal, cannot be $c_D/\sqrt3$ along all the axes, if the energy and the momentum are the only conserved quantities. The speeds $c(e)$ and $w(e)$ are called drifting and driftless in the literature, going back to Hardy \cite{har}. For isotropic systems they were compared by Sendra et al.\ \cite{sen}, who explained that when the collisions conserving the momentum dominate the correct speed is the drifting one, and who remarked that the driftless one is typically bigger, as it was seen for many cubic crystals in \cite{vko}. The drift speed computed in \cite{mar} is, in our notations, the speed $w(e)$, and with the elastic constants at 4.2 K we obtain 742 m/s and 834 m/s. Our next result shows that both speeds can be seen on the same pulse, one at the beginning, and the other one later:

\begin{main}
When a plane is heated at time $0$, in an arbitrary crystal, the mean square distance $m(t)$ from this plane, in the direction $e$, has the following properties:
\begin{enumerate}
\item $m(t)/t^2$ decreases, starting from $w(e)^2$.

\item If the collisions conserve the momentum, as in Theorem A, then $m(t)/t^2$ converges to $c(e)^2$.

\item If the collisions have rate $\gamma$, with a part $\rho<1$ of them conserving the momentum, then
$$m(t)=2c(e)^2h_{(1-\rho)\gamma}(t)+2(w(e)^2-c(e)^2)h_\gamma(t)\quad,\quad h_a(t)=\frac{at-1+e^{-at}}{a^2}$$
and in particular $m(t)\simeq2\alpha t$ at long times, with $\alpha=c(e)^2/((1-\rho)\gamma)+(w(e)^2-c(e)^2)/\gamma$.
\end{enumerate}
\end{main}

Here (1) and (2) come from a known formula for $m(t)$, in terms of the correlations of the heat current \cite{lhl}, and in (3) we use the model of Callaway \cite{cal}. Thus the 3 regimes, namely free flight, second sound and diffusion, are seen by a single explicit formula, and second sound appears for $1/\gamma<<t<<1/((1-\rho)\gamma)$. In order to have a better picture of the pulse, we prove as well:

\begin{main}
In the model of Callaway with $\rho=1$, a pulse heating a plane, with the same temperature for all the phonons, and with an even smooth profile with compact support, splits at long times into $2$ Gaussian pulses, traveling with speeds $\pm c(e)$, and having variance $2Gt/\gamma$, where
$$G=\frac{1}{2}\left(w(e)^2+\frac{E[(v\cdot e)^2u_s^2]}{c(e)^2}-2c(e)^2\right)$$
with $u_s=\left<M^{-1}e,s\right>/d$ being the projection of $v\cdot e$ on the space spanned by $s_1,\ldots,s_d$.
\end{main}

This is in the spirit of the classical work of Ellis and Pinsky \cite{epi} on the linear Boltzmann equation for gases. In an experiment the length $L$ of the crystal is fixed, and what is measured is the time when the temperature of the other face is maximal. Here the next order is important, and is as follows:

\begin{main}
In the model of Callaway with $\rho=1$, assume that $e$ is the direction of a rotation axis of the crystal, and consider a plane heater, with an even smooth profile with compact support. Then the maximum of the pulse arrives at distance $L$ at the time
$$t_L=\frac{L}{c(e)}-\frac{\delta}{\gamma}+o(1)$$
for $L\to\infty$, with $\delta$ depending only on the elastic constants, and on the heater. For an isotropic crystal in dimension $3$, with arbitrary speeds of sound, and with a heater giving the same temperature to all the phonons, we have $\delta\geq2\sqrt{3/5}-1/2=1.049\ldots$, and when all the speeds are equal, $\delta=6/5$.
\end{main}

Thus the pulse is in advance, in the isotropic case, and we will see that this happens for bismuth too, by about the time of one collision, or of 2 collisions when the heater is a black body, and the speed $L/t_L$ is bigger than $c(e)$. All this is for a plane heater, covering the whole face of the crystal. When the heater is small, second sound is a spherical wave, and the advance is much bigger:

\begin{main}
In the model of Callaway with $\rho=1$, in dimension $3$, assume that $e$ is the direction of a rotation axis, and that the heat is deposited at time $0$ near a point, with the same temperature for all the phonons, and with a smooth profile. Then the maximum of the temperature at distance $L$, in the direction $e$, is reached at the time
$$t_L=\frac{L}{c(e)}-\sqrt{\frac{2GL}{\gamma c(e)^3}}+o(\sqrt{L})$$
with $G$ being as in Theorem C.
\end{main}

As an example, for 3.86 mm of bismuth along the trigonal axis, with 3.6 collisions per $\mu$s, which is the rate found in \cite{ndy} at 3 K, we have $L/c=6.16$ $\mu$s, and the advance given by this formula is 1.51 $\mu$s, so we obtain 4.65 $\mu$s. The measured time is about 4.6 $\mu$s, and this corresponds to a speed of 840 m/s, while the true speed of second sound is 626 m/s. Of course, the true heater is not a point, and for a wider one the same arrival time corresponds to a smaller rate.

There is another effect making the pulses arrive early, which is that the phonons of low energy $\omega$ collide less than the other ones, with a rate behaving as $\omega^p$. We will see that, when $d/2<p<d$, the difference between $t_L$ and $L/c(e)$, for a plane heater, is no longer bounded, and has order $L^{1-d/(2p)}$. For bismuth, with $p=2$, this is an advance of order $L^{1/4}$, so the effect is weaker than the one of a small heater.

When some of the collisions destroy the momentum, one can ask about the existence of waves, meaning modes which are not real, and which decay slower than the free flight. In \cite{top} we found the exact threshold for an isotropic crystal with one speed of sound, which is $\rho=0.1451$ in dimension 3. For several speeds the critical damping was computed numerically by Beck and Beck \cite{bbe}. Here is what we can prove in this case, with bounds which do not depend on the speeds:

\begin{main}
Consider an isotropic crystal in dimension $d\geq2$, in the model of Callaway with $\rho<1$, and let $m=\sqrt\pi\,\Gamma(d/2)/\Gamma((d-1)/2)$.
\begin{enumerate}
\item For arbitrary speeds of sound, there are waves at certain wavelengths, as soon as
$$\rho>\frac{m^2}{4d}$$
and this number is $\pi^2/48=0.2056\ldots$ in dimension $3$, and $1/8$ in dimension $2$.

\item For at most $d$ branches, as for the usual solids, there are waves as soon as
$$\rho>\frac{z_0(m-z_0)}{d}\quad,\quad z_0=m-\sqrt{m^2-d+2}$$
and this number is $0.1451\ldots$ in dimension $3$, and $0$ in dimension $2$.
\end{enumerate}
\end{main}

In (2) the bound is the exact threshold for one speed of sound, and it is not optimal when the speeds are different, because there the waves appear a bit earlier. Without the assumption on the number of branches, our proof of (2) does not work.

Finally, we compute the heat pulses in bismuth, with a heater emitting phonons as a black body. For a plane heater the pulses arrive too late, by about 1 $\mu$s, when compared to \cite{ndy}. For a heater and a thermometer which are small disks the situation is much better. We take a rate growing as $T^5$ for the collisions which conserve the momentum, and a rate compatible with the thermal conductivity for the collisions which destroy it. For disks of radius 2 mm, by choosing the rate at 3 K, and a constant loss of momentum, we obtain all the arrival times along the trigonal axis, from 1.4 K to 4 K, with a root mean square error of 0.08 $\mu$s. As a test, with the same rate, and with no constant loss, we obtain for the second crystal, along the binary axis, the arrival times 9.9, 10.4 and 10.8 $\mu$s, while the measured ones are about 10.0, 10.7 and 11.0 $\mu$s. What remains to be explained is mainly the origin of the constant loss in the first crystal.

The paper is organized as follows: in section 1 we present the experiment, in sections 2--3 we discuss the phonons and their collisions, in sections 4--5 we study the speed of second sound, in sections 6--7 we study the pulses, in section 8 we compute the arrival times, in section 9 we discuss the small heaters, and the long phonons, in section 10 we discuss the waves, and in sections 11--12 we do the computations for bismuth, and we go back to the experiment.

\medskip

{\em Acknowledgements.} We thank GPT 6.3 for a careful report on this paper, which corrected several mistakes, and which contributed a lot to its content. The bound for at most $d$ branches in Theorem F, and the formula for the arrival time when the phonons of low energy collide less, are due to him, as well as the fact that the velocities have no atoms.

\section{The experiment from 1972}

Let us first present the measurements from \cite{ndy}. The crystals of bismuth were very pure, and had thin films on 2 opposite faces, with a heater on one side, and a superconducting thermometer on the other side. The heater was used during less than 1 $\mu$s, with a small power, so that the temperature increased by less than 0.1 K, and we can use a linear theory. What was recorded is the temperature of the second film, as a function of time. The lengths and the directions are as follows:

\begin{enumerate}
\item A length of 3.86 mm, along the trigonal axis. The pulses are shown at several temperatures, from 1.38 K to 4.04 K, and another picture shows 24 arrival times, which are the times of the maximum, from 1.4 K to 4 K.

\item A length of 9.06 mm, along the binary axis. Here the pulses are shown from 1.3 K to 3.5 K, without a picture of the arrival times. At 1.3 K there are 3 peaks, and from 3 K on there is only one.

\item The bisectrix direction, which is orthogonal to the other ones. Here there is no picture, but the results are said to be similar, with the same speed.
\end{enumerate}

We have read the numbers from a scan of these pictures, where a pixel is about 0.02 $\mu$s. Here are the arrival times along the trigonal axis, together with the 3 times which could explain them, namely the arrival of the slow transverse phonons without collisions, and the time $L/c$ for the speed $c=780$ m/s reported in \cite{ndy}, and for the speed $c=626$ m/s coming from the formula of Maris:

\begin{center}
\begin{tikzpicture}[xscale=3.4,yscale=2]
\draw[->] (1.2,3.3)--(4.45,3.3) node[right]{\small K};
\draw[->] (1.2,3.3)--(1.2,6.6) node[above]{\small $\mu$s};
\foreach \x in {1.5,2,2.5,3,3.5,4} \draw (\x,3.34)--(\x,3.26) node[below]{\small \x};
\foreach \y in {4,5,6} \draw (1.22,\y)--(1.18,\y) node[left]{\small \y};
\draw[brown,dashed] (1.2,3.70)--(4.3,3.70) node[right]{\small free flight};
\draw[blue,dashed] (1.2,4.95)--(4.3,4.95) node[right]{\small 780 m/s};
\draw[magenta,dashed] (1.2,6.16)--(4.3,6.16) node[right]{\small 626 m/s};
\foreach \x/\y in {1.41/3.73,1.54/3.73,1.76/3.75,1.96/3.83,2.08/3.86,2.14/3.88,2.26/3.98,2.42/4.15,2.56/4.28,2.69/4.39,2.76/4.40,2.89/4.51,2.94/4.54,3.10/4.63,3.18/4.67,3.21/4.70,3.25/4.75,3.32/4.84,3.35/4.82,3.40/4.85,3.54/5.08,3.67/5.44,3.90/5.63,4.03/5.95} \fill (\x,\y) circle(.022 and .037);
\end{tikzpicture}

\smallskip

{\footnotesize The arrival times from 1972, for 3.86 mm of bismuth along the trigonal axis.}
\end{center}

The reported speed comes from the region around 3.3 K, where the arrival time increases slowly, before increasing again, because of the collisions which destroy the momentum. However, there is no true plateau in this picture, and the points just cross the line of 780 m/s.

Along the binary axis, we have read from the picture of the pulses in \cite{ndy} the following times, with a precision of about 0.1 $\mu$s, due to the width of the maxima, and with the last line giving the distance divided by the time, in km/s:
\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
&1.3 K, first&1.3 K, second&1.3 K, third&3 K&3.3 K&3.48 K\\
\hline
time&4.0&5.6&9.1&10.0&10.7&11.0\\
\hline
speed&2.27&1.62&1.00&0.91&0.85&0.82\\
\hline
\end{tabular}
\end{center}

Here the speed of second sound reported in \cite{ndy} is again 780 m/s, while the formula of Maris gives 657 m/s, and the arrival time 13.79 $\mu$s. So, along both axes the pulses come too early for the formula of Maris, and we will have to understand why.

There are also several things that we do not know. The sizes of the crystals, and those of the heater and of the thermometer, are not given in \cite{ndy}. The exact duration and shape of the heat pulse are not given either. The 2 pictures for the trigonal axis are not exactly compatible, because the maxima of the pulses are later than the corresponding arrival times, by 0.1--0.4 $\mu$s. Also, all the pulses have a long tail, which is ascribed in \cite{ndy} to electronic effects.

Regarding the other data, the heat capacity at low temperatures is $C=5.5\cdot10^{-5}\,T^3$ J/cm$^3$K, as in \cite{kmd}, and for the thermal conductivity we will use 2 values. For a good crystal with section $8.8\times8.6$ mm the maximum is 86 W/cmK, at 3.5 K \cite{kre}. For a crystal with section $1.73\times1.73$ mm the phonon conductivity at 4.5 K is 11.8 W/cmK \cite{gmf}. These are other crystals than the ones in \cite{ndy}, so they can only tell us the order of magnitude of the losses of momentum there.

In what follows we will forget about all this, until section 11, and do some mathematics. We first need to know what the phonons are, and how fast second sound is, for an anisotropic crystal. Then we need to know when a pulse arrives, for a crystal of finite length.

\section{Phonons at low temperatures}

At low temperatures only the long phonons are present, and these are described by the elastic constants. In dimension $d$, a phonon has a wave vector $k\in\mathbb R^d-\{0\}$ and a branch $j$, and its energy is $\omega=|k|c_j(n)$, where $n=k/|k|$, and where $c_j(n)=c_j(-n)>0$ is the speed of sound in the direction $n$. In dimension 3 there are 3 branches, and the numbers $\rho_mc_j(n)^2$, with $\rho_m$ being the density, are the eigenvalues of the Christoffel matrix $\sum_{bc}C_{abcd}n_bn_c$, with $C_{abcd}$ being the elastic constants. We only need the fact that the ordered functions $c_j$ are Lipschitz.

The velocity of a phonon is $v=\nabla_k\omega$. In an anisotropic crystal this is not parallel to $k$. We will use as well the slowness $s=k/\omega=n/c_j(n)$. Both $v,s$ are odd, and do not depend on $|k|$.

The contribution of each phonon to the heat capacity, at temperature $T$, is $b(\omega)=x^2e^x/(e^x-1)^2$, with $x=\omega/T$, in suitable units. We denote by $X$ the space of all pairs $(j,k)$, with the probability measure which is proportional to $b(\omega)dk$, and by $E$ the corresponding average. By integrating over $|k|$, for a function depending only on $j,n$ we have
$$E[F]=\frac{\sum_j\int F(j,n)c_j(n)^{-d}dn}{\sum_j\int c_j(n)^{-d}dn}$$
so the temperature disappears, and the slow phonons are the most important ones. The following simple fact is the key to everything that follows. It is due to Maris \cite{mas}, who proved it for any energies $\omega$, in terms of the entropy. At low temperatures the statement and proof are as follows:

\begin{proposition}
For any crystal we have $v\cdot s=1$, and $E[v_as_b]=\delta_{ab}/d$.
\end{proposition}

\begin{proof}
The function $\omega$ is homogeneous of degree 1 in $k$, so $k\cdot\nabla_k\omega=\omega$, which gives the first formula. For the second one, let $H$ be the function satisfying $H'(\omega)=b(\omega)/\omega$ and $H(\infty)=0$, which has a logarithmic singularity at 0. By integrating by parts we have
$$\sum_j\int\frac{b(\omega)}{\omega}\cdot\frac{\partial\omega}{\partial k_a}k_b\,dk=\sum_j\int\frac{\partial H(\omega)}{\partial k_a}k_b\,dk=-\delta_{ab}\sum_j\int H(\omega)dk$$
with no contribution from $k=0$, because $k_bH(\omega)\to0$ there. Thus $E[v_as_b]$ is a multiple of $\delta_{ab}$, and by the first formula its trace is 1.
\end{proof}

In other words, although $v$ and $s$ can have quite different directions, for each phonon, they are related on average as in the isotropic case. In the isotropic case we have $v=c_jn$ and $s=n/c_j$, and the above formula is clear.

The velocities have a second general property, which will be needed later, for the pulses. This uses the fact that the speeds of sound come from elasticity, in dimension $d\geq2$:

\begin{proposition}
For the phonons of a crystal, given by the eigenvalues of a Christoffel matrix, the law of $v\cdot e$ has no atoms, for any direction $e$.
\end{proposition}

\begin{proof}
Assume that $v\cdot e=a$ on a set of positive measure. Since $v$ does not depend on $|k|$, this is a condition on $k$, and there is a line $k=b+te$, with $b\neq0$ orthogonal to $e$, where it holds for a set of numbers $t$ of positive measure. On this line the Christoffel matrix $\Gamma(t)$, divided by the density, is polynomial in $t$, symmetric and strictly positive. So, its eigenvalues can be chosen analytic in $t$, and the same holds for their square roots, which are the energies. The derivative of one of these energies is then equal to $a$ on a set of positive measure, and so everywhere, and this energy is $at+h$. Thus the polynomial $\det(\Gamma(t)-(at+h)^2)$ vanishes for any $t$. If $a\neq0$, at $t=-h/a$ this contradicts the strict positivity of $\Gamma(t)$. If $a=0$ this is a contradiction too, because the eigenvalues of $\Gamma(t)$ go to $\infty$ for $t\to\infty$.
\end{proof}

As an example, which will be our main one, bismuth has a trigonal axis, that we denote by $z$, and a binary axis $x$ orthogonal to it. The elastic constants at 4.2 K, from \cite{lsa}, as quoted in \cite{cmf}, are as follows, in GPa:
\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
$C_{11}$&$C_{12}$&$C_{13}$&$C_{14}$&$C_{33}$&$C_{44}$\\
\hline
69.3&24.5&25.4&8.40&40.4&13.5\\
\hline
\end{tabular}
\end{center}

The density at this temperature is 9919 kg/m$^3$, by using the volume of the unit cell quoted in \cite{cmf}. The program {\tt elastic.py} computes the speeds of sound, and then $v,s$ and their averages, on a grid having $5.4\cdot10^5$ modes. Along the 2 axes, the speeds of sound in km/s are:
\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
trigonal axis&1.167&1.167&2.018\\
\hline
binary axis&0.923&1.664&2.643\\
\hline
\end{tabular}
\end{center}

Thus the speeds vary by a factor of almost 3. The Debye speed $c_D$, defined by $c_D^{-3}$ being the average of $c_j(n)^{-3}$, is 1.316 km/s, and this corresponds to a Debye temperature of 119.8 K. The value used in \cite{ndy}, coming from the heat capacity, is 120 K, so the elastic constants and the heat capacity agree very well.

\section{Collisions and conservation laws}

Let $f:X\to\mathbb R$ be the deviation from the equilibrium, normalized such that each mode $x\in X$ has energy proportional to $f(x)$, times its heat capacity. The temperature is then $T=E[f]$, and the density of momentum is given by the numbers $E[fs_a]$. We use the real space $L^2(X)$, and its complexification, with scalar product $\left<f,g\right>=E[f\bar{g}]$. The linear Boltzmann equation is
$$\frac{\partial f}{\partial t}+v\cdot\nabla f=-\Omega f$$
where $\Omega$ is the collision operator, which is symmetric and positive. We use the following notions:

\begin{definition}
A crystal is a space of phonons $X$ as above, with a bounded positive operator $\Omega$ on $L^2(X)$, which commutes with $k\to-k$, and whose restriction to the orthogonal of its kernel is invertible, such that $\Omega1=0$.
\begin{enumerate}
\item The momentum is conserved when the kernel of $\Omega$ is the space $K$ spanned by $1,s_1,\ldots,s_d$.

\item We are in the model of Callaway, with rate $\gamma>0$ and with $\rho\in[0,1]$, when we have $\Omega=\gamma(1-P_1-\rho P_s)$, with $P_1,P_s$ being the projections on the constants, and on $span(s_1,\ldots,s_d)$.
\end{enumerate}
\end{definition}

Observe that $1$ and $s_a$ are orthogonal, because $s_a$ is odd. In the model of Callaway, the deviation relaxes with rate $(1-\rho)\gamma$ for the momentum, and with rate $\gamma$ for everything else, and $\rho$ is the part of the collisions which conserve the momentum. The physicists write $\gamma=1/\tau_N+1/\tau_R$, with $\tau_N$ being the time between normal collisions, and $\tau_R$ being the time between the resistive ones, and so $\rho\gamma=1/\tau_N$. For $\rho=1$ the momentum is conserved, in the above sense.

The assumption that $\Omega$ is bounded, with a gap above 0, is not satisfied by the true collisions, because the rates go to 0 for the long phonons. This is a simplification that we have to make here.

We are interested in plane pulses. Let $e$ be a unit vector, and let us set $u=v\cdot e$. We heat the plane orthogonal to $e$ passing through 0, at time 0, by giving the same temperature to all the phonons there. Then $T$ depends only on the coordinate $x=r\cdot e$ of the point $r$, and on the time, and its Fourier transform is
$$T(q,t)=\int T(x,t)e^{-iqx}dx=\left<e^{-t(\Omega+iqu)}1,1\right>$$
when the total energy is normalized to be 1. By symmetry this is real, and even in $q$. If the heated plane is the surface of the crystal, and if the phonons arriving there are sent back with the velocity reversed, we have the same problem on a half-space.

\begin{center}
\begin{tikzpicture}[scale=.9]
\fill[brown!12] (0,0) rectangle (8,2.6);
\fill[magenta] (-.18,0) rectangle (0,2.6);
\fill[blue] (8,0) rectangle (8.18,2.6);
\draw (0,0) rectangle (8,2.6);
\node[magenta] at (-1.1,1.3){\small heater};
\node[blue] at (9.5,1.3){\small thermometer};
\draw[->,magenta,thick] (0.1,2.1)--(7.9,1.6);
\node at (4,2.25){\small free flight};
\draw[blue,thick] plot[domain=0.3:7.7,samples=120] (\x,{.85+.33*exp(-(\x-5)^2*3)+.16*exp(-(\x-1.2)^2*3)});
\node at (2.9,.45){\small second sound};
\draw[<->] (0,-.3)--(8,-.3) node[midway,below]{\small $L$};
\end{tikzpicture}

\smallskip

{\footnotesize A heat pulse. For bismuth $L$ is 3.86 mm along the trigonal axis, and 9.06 mm along the binary axis.}
\end{center}

The modes are the eigenvalues of $-(\Omega+iqu)$. In the model of Callaway the free flight gives the continuous spectrum, on the line $Re(s)=-\gamma$, when the law of $u$ has no atoms. We will use the following fact, which comes from the symmetries:

\begin{proposition}
If $P_s$ is the projection on $span(s_1,\ldots,s_d)$, then
$$P_su=\frac{1}{d}\left<M^{-1}e,s\right>\quad,\quad ||P_su||^2=\frac{1}{d^2}\left<M^{-1}e,e\right>$$
where $M_{ab}=E[s_as_b]$. We have $\left<u,1\right>=0$, and $\left<us_a,s_b\right>=0$ for any $a,b$.
\end{proposition}

\begin{proof}
The matrix $M$ is invertible, because $s$ takes values in all the directions. If $P_su=\sum_by_bs_b$ then $(My)_a=\left<u,s_a\right>=e_a/d$, by Proposition 2.1, so $y=M^{-1}e/d$, and $||P_su||^2=\left<My,y\right>=\left<e,M^{-1}e\right>/d^2$. The last assertions hold because $u$ and $us_as_b$ are odd.
\end{proof}

This is all that we need to know about the phonons, for computing the speed of second sound. Observe that only the averages of the slowness appear, and not the velocities, which are more difficult to compute, and which have singularities at the directions where 2 branches meet.

\section{The speed of second sound}

Assume now that the momentum is conserved. At $q=0$ the operator $-(\Omega+iqu)$ has the eigenvalue 0, with multiplicity $d+1$, separated from the rest of the spectrum. For $q$ small these $d+1$ eigenvalues move, and we have the following result, where the formula of $c(e)$ is the one from \cite{mas}:

\begin{theorem}
Assume that the momentum is conserved, and set $c(e)=||P_su||$. For $q\to0$ there are $d+1$ modes close to $0$, namely:
\begin{enumerate}
\item There are $2$ modes $\pm iqc(e)-q^2D+O(q^3)$, with $D=\left<\Omega^{-1}\eta,\eta\right>$, where $\eta=(u-c(e))\chi$, and where $\chi=(1+P_su/c(e))/\sqrt2$.

\item A number of $d-1$ modes which are $O(q^2)$.
\end{enumerate}
In particular, the speed of second sound is given by $c(e)^2=\left<M^{-1}e,e\right>/d^2$.
\end{theorem}

\begin{proof}
Since $u$ is bounded, this is usual perturbation theory. At the first order, we must diagonalize $P_KuP_K$, with $P_K$ being the projection on $K$. By Proposition 3.2, this operator maps $1\to P_su$, and maps $s_a\to\left<s_a,u\right>1$. Thus it maps $P_su\to||P_su||^21$, and vanishes on the vectors of $span(s_1,\ldots,s_d)$ which are orthogonal to $P_su$. So its eigenvalues are $\pm c(e)$, with eigenvectors $(1\pm P_su/c(e))/\sqrt2$, and 0 with multiplicity $d-1$. For the eigenvalue $c(e)$, which is simple, the component of $u\chi$ orthogonal to $K$ is $(u-c(e))\chi=\eta$, and the second order term is $-q^2\left<\Omega^{-1}\eta,\eta\right>$. The other sign is similar, by using $k\to-k$.
\end{proof}

The speed $c(e)$ is not zero, because $M$ is invertible. The fact that $c(e)^2$ is a quadratic form in $e$ has a simple consequence. Let us set $Q=M^{-1}/d^2$. At long times and distances the temperature satisfies the wave equation
$$\frac{\partial^2T}{\partial t^2}=\sum_{ab}Q_{ab}\frac{\partial^2T}{\partial r_a\partial r_b}$$
and so, by a linear change of coordinates, we are in the isotropic case. Thus we have the following result, which is from \cite{mas} too:

\begin{theorem}
Assume that the momentum is conserved. Then the front of the heat coming from a point at time $0$ is at time $t$, for $t$ large, the ellipsoid $\left<Q^{-1}r,r\right>=t^2$, with $Q=M^{-1}/d^2$. This is a sphere for cubic crystals. For crystals having an axis of order $3$, $4$ or $6$ it is an ellipsoid of revolution around it, so that
$$c(e)^2=c_\parallel^2\cos^2\theta+c_\perp^2\sin^2\theta$$
with $\theta$ being the angle between $e$ and the axis. In all the cases, this ellipsoid depends only on the elastic constants, and not on the temperature, or on the collisions.
\end{theorem}

\begin{proof}
The plane wave with direction $e$ which passes through 0 at time 0 is at time $t$ on the plane $r\cdot e=t\left<Qe,e\right>^{1/2}$, by Theorem 4.1, and the envelope of these planes is the ellipsoid in the statement. The matrix $M$ commutes with the symmetries of the crystal, which gives the assertions about the cubic crystals, and about the crystals with an axis.
\end{proof}

In the isotropic case, with $S_k=\sum_jc_j^{-k}$, we have $M=S_{d+2}/(dS_d)$, and we recover the known formula $c^2=S_d/(dS_{d+2})$, which in dimension 3 appears in \cite{bbe}. In general, the eigenvalues of $Q$ are computed by averaging over the directions. For bismuth, {\tt elastic.py} gives the following speeds, in km/s, with the last column being computed with the elastic constants at room temperature, from \cite{elr}:
\begin{center}
\begin{tabular}{|c|c|c|}
\hline
&at 4.2 K&at 301 K\\
\hline
$c_\parallel$&0.626&0.585\\
\hline
$c_\perp$&0.657&0.609\\
\hline
\end{tabular}
\end{center}

Maris found 0.62 and 0.65, by using data from \cite{elr}. Thus second sound in bismuth is almost isotropic, and the difference between the 2 speeds is $5\%$, in contrast with the speeds of sound, which vary by a factor of almost 3. By Theorem 4.2 the speeds along the 2 axes orthogonal to the trigonal axis are equal, by symmetry. Here are, in the plane which contains the trigonal axis and is orthogonal to the binary one, the points reached after 1 $\mu$s by the phonons flying freely in this plane, and by second sound:

\begin{center}
\begin{tikzpicture}[scale=1.75]
\draw[->,gray] (-3,0)--(3.05,0);
\draw[->,gray] (0,-2.25)--(0,2.35) node[right,black]{\small trigonal axis};
\foreach \x in {-2,-1,1,2} \draw[gray] (\x,.04)--(\x,-.04) node[below,black]{\footnotesize \x};
\draw[brown,thick] plot coordinates {(2.667,-0.523)(2.666,-0.490)(2.665,-0.457)(2.663,-0.421)(2.659,-0.385)(2.655,-0.346)(2.649,-0.306)(2.642,-0.264)(2.633,-0.220)(2.622,-0.173)(2.610,-0.124)(2.595,-0.072)(2.578,-0.018)(2.559,0.039)(2.537,0.099)(2.512,0.162)(2.483,0.228)(2.452,0.297)(2.416,0.368)(2.377,0.443)(2.334,0.519)(2.288,0.597)(2.238,0.677)(2.184,0.757)(2.128,0.837)(2.069,0.916)(2.007,0.994)(1.944,1.069)(1.881,1.142)(1.816,1.212)(1.752,1.278)(1.688,1.340)(1.625,1.398)(1.564,1.452)(1.503,1.502)(1.445,1.548)(1.387,1.591)(1.332,1.631)(1.278,1.667)(1.225,1.700)(1.173,1.731)(1.123,1.759)(1.073,1.785)(1.024,1.809)(0.975,1.832)(0.927,1.853)(0.878,1.872)(0.830,1.890)(0.780,1.907)(0.730,1.922)(0.678,1.937)(0.625,1.951)(0.570,1.963)(0.512,1.974)(0.451,1.985)(0.388,1.994)(0.320,2.002)(0.248,2.009)(0.171,2.014)(0.088,2.017)(0.000,2.018)(-0.094,2.017)(-0.195,2.013)(-0.301,2.006)(-0.414,1.996)(-0.531,1.982)(-0.651,1.964)(-0.774,1.943)(-0.898,1.919)(-1.020,1.891)(-1.139,1.861)(-1.255,1.828)(-1.364,1.794)(-1.467,1.759)(-1.563,1.724)(-1.652,1.688)(-1.734,1.653)(-1.809,1.619)(-1.877,1.585)(-1.940,1.552)(-1.997,1.520)(-2.050,1.489)(-2.097,1.459)(-2.141,1.429)(-2.181,1.401)(-2.218,1.374)(-2.252,1.347)(-2.283,1.321)(-2.312,1.296)(-2.339,1.271)(-2.364,1.247)(-2.387,1.223)(-2.408,1.199)(-2.429,1.176)(-2.447,1.154)(-2.465,1.131)(-2.482,1.109)(-2.497,1.087)(-2.512,1.065)(-2.526,1.043)(-2.539,1.021)(-2.551,1.000)(-2.563,0.978)(-2.573,0.956)(-2.584,0.934)(-2.593,0.911)(-2.602,0.889)(-2.610,0.866)(-2.618,0.843)(-2.626,0.820)(-2.632,0.796)(-2.638,0.772)(-2.644,0.747)(-2.649,0.722)(-2.653,0.696)(-2.657,0.669)(-2.661,0.642)(-2.663,0.613)(-2.665,0.584)(-2.666,0.554)(-2.667,0.523)(-2.666,0.490)(-2.665,0.457)(-2.663,0.421)(-2.659,0.385)(-2.655,0.346)(-2.649,0.306)(-2.642,0.264)(-2.633,0.220)(-2.622,0.173)(-2.610,0.124)(-2.595,0.072)(-2.578,0.018)(-2.559,-0.039)(-2.537,-0.099)(-2.512,-0.162)(-2.483,-0.228)(-2.452,-0.297)(-2.416,-0.368)(-2.377,-0.443)(-2.334,-0.519)(-2.288,-0.597)(-2.238,-0.677)(-2.184,-0.757)(-2.128,-0.837)(-2.069,-0.916)(-2.007,-0.994)(-1.944,-1.069)(-1.881,-1.142)(-1.816,-1.212)(-1.752,-1.278)(-1.688,-1.340)(-1.625,-1.398)(-1.564,-1.452)(-1.503,-1.502)(-1.445,-1.548)(-1.387,-1.591)(-1.332,-1.631)(-1.278,-1.667)(-1.225,-1.700)(-1.173,-1.731)(-1.123,-1.759)(-1.073,-1.785)(-1.024,-1.809)(-0.975,-1.832)(-0.927,-1.853)(-0.878,-1.872)(-0.830,-1.890)(-0.780,-1.907)(-0.730,-1.922)(-0.678,-1.937)(-0.625,-1.951)(-0.570,-1.963)(-0.512,-1.974)(-0.451,-1.985)(-0.388,-1.994)(-0.320,-2.002)(-0.248,-2.009)(-0.171,-2.014)(-0.088,-2.017)(-0.000,-2.018)(0.094,-2.017)(0.195,-2.013)(0.301,-2.006)(0.414,-1.996)(0.531,-1.982)(0.651,-1.964)(0.774,-1.943)(0.898,-1.919)(1.020,-1.891)(1.139,-1.861)(1.255,-1.828)(1.364,-1.794)(1.467,-1.759)(1.563,-1.724)(1.652,-1.688)(1.734,-1.653)(1.809,-1.619)(1.877,-1.585)(1.940,-1.552)(1.997,-1.520)(2.050,-1.489)(2.097,-1.459)(2.141,-1.429)(2.181,-1.401)(2.218,-1.374)(2.252,-1.347)(2.283,-1.321)(2.312,-1.296)(2.339,-1.271)(2.364,-1.247)(2.387,-1.223)(2.408,-1.199)(2.429,-1.176)(2.447,-1.154)(2.465,-1.131)(2.482,-1.109)(2.497,-1.087)(2.512,-1.065)(2.526,-1.043)(2.539,-1.021)(2.551,-1.000)(2.563,-0.978)(2.573,-0.956)(2.584,-0.934)(2.593,-0.911)(2.602,-0.889)(2.610,-0.866)(2.618,-0.843)(2.626,-0.820)(2.632,-0.796)(2.638,-0.772)(2.644,-0.747)(2.649,-0.722)(2.653,-0.696)(2.657,-0.669)(2.661,-0.642)(2.663,-0.613)(2.665,-0.584)(2.666,-0.554)(2.667,-0.523)};
\draw[blue,thick] plot coordinates {(1.503,0.564)(1.503,0.581)(1.502,0.599)(1.501,0.616)(1.499,0.632)(1.497,0.648)(1.495,0.664)(1.492,0.679)(1.489,0.694)(1.486,0.709)(1.483,0.723)(1.479,0.737)(1.474,0.750)(1.470,0.764)(1.465,0.777)(1.460,0.789)(1.455,0.802)(1.449,0.814)(1.443,0.826)(1.437,0.838)(1.430,0.850)(1.423,0.861)(1.416,0.873)(1.409,0.884)(1.401,0.895)(1.393,0.906)(1.384,0.916)(1.376,0.927)(1.367,0.937)(1.357,0.948)(1.347,0.958)(1.337,0.968)(1.326,0.978)(1.315,0.988)(1.303,0.997)(1.291,1.007)(1.279,1.016)(1.266,1.025)(1.252,1.034)(1.238,1.043)(1.223,1.052)(1.208,1.061)(1.192,1.069)(1.175,1.078)(1.157,1.086)(1.139,1.094)(1.119,1.101)(1.099,1.109)(1.078,1.116)(1.056,1.123)(1.033,1.129)(1.008,1.136)(0.983,1.141)(0.956,1.147)(0.928,1.151)(0.898,1.156)(0.867,1.159)(0.834,1.162)(0.800,1.165)(0.764,1.166)(0.726,1.167)(0.686,1.166)(0.644,1.164)(0.600,1.162)(0.555,1.157)(0.507,1.152)(0.456,1.144)(0.404,1.135)(0.349,1.124)(0.293,1.112)(0.234,1.097)(0.173,1.080)(0.110,1.060)(0.046,1.038)(-0.020,1.014)(-0.087,0.987)(-0.154,0.958)(-0.223,0.927)(-0.292,0.893)(-0.360,0.856)(-0.429,0.818)(-0.496,0.778)(-0.563,0.736)(-0.627,0.693)(-0.690,0.648)(-0.751,0.603)(-0.810,0.557)(-0.866,0.510)(-0.919,0.464)(-0.970,0.417)(-1.017,0.371)(-1.062,0.325)(-1.104,0.279)(-1.143,0.235)(-1.179,0.191)(-1.212,0.149)(-1.243,0.107)(-1.272,0.067)(-1.298,0.028)(-1.322,-0.010)(-1.344,-0.046)(-1.363,-0.082)(-1.381,-0.116)(-1.398,-0.149)(-1.412,-0.181)(-1.426,-0.212)(-1.437,-0.241)(-1.448,-0.270)(-1.457,-0.297)(-1.466,-0.324)(-1.473,-0.350)(-1.479,-0.374)(-1.485,-0.398)(-1.489,-0.421)(-1.493,-0.444)(-1.496,-0.465)(-1.499,-0.486)(-1.500,-0.506)(-1.502,-0.526)(-1.503,-0.545)(-1.503,-0.564)(-1.503,-0.581)(-1.502,-0.599)(-1.501,-0.616)(-1.499,-0.632)(-1.497,-0.648)(-1.495,-0.664)(-1.492,-0.679)(-1.489,-0.694)(-1.486,-0.709)(-1.483,-0.723)(-1.479,-0.737)(-1.474,-0.750)(-1.470,-0.764)(-1.465,-0.777)(-1.460,-0.789)(-1.455,-0.802)(-1.449,-0.814)(-1.443,-0.826)(-1.437,-0.838)(-1.430,-0.850)(-1.423,-0.861)(-1.416,-0.873)(-1.409,-0.884)(-1.401,-0.895)(-1.393,-0.906)(-1.384,-0.916)(-1.376,-0.927)(-1.367,-0.937)(-1.357,-0.948)(-1.347,-0.958)(-1.337,-0.968)(-1.326,-0.978)(-1.315,-0.988)(-1.303,-0.997)(-1.291,-1.007)(-1.279,-1.016)(-1.266,-1.025)(-1.252,-1.034)(-1.238,-1.043)(-1.223,-1.052)(-1.208,-1.061)(-1.192,-1.069)(-1.175,-1.078)(-1.157,-1.086)(-1.139,-1.094)(-1.119,-1.101)(-1.099,-1.109)(-1.078,-1.116)(-1.056,-1.123)(-1.033,-1.129)(-1.008,-1.136)(-0.983,-1.141)(-0.956,-1.147)(-0.928,-1.151)(-0.898,-1.156)(-0.867,-1.159)(-0.834,-1.162)(-0.800,-1.165)(-0.764,-1.166)(-0.726,-1.167)(-0.686,-1.166)(-0.644,-1.164)(-0.600,-1.162)(-0.555,-1.157)(-0.507,-1.152)(-0.456,-1.144)(-0.404,-1.135)(-0.349,-1.124)(-0.293,-1.112)(-0.234,-1.097)(-0.173,-1.080)(-0.110,-1.060)(-0.046,-1.038)(0.020,-1.014)(0.087,-0.987)(0.154,-0.958)(0.223,-0.927)(0.292,-0.893)(0.360,-0.856)(0.429,-0.818)(0.496,-0.778)(0.563,-0.736)(0.627,-0.693)(0.690,-0.648)(0.751,-0.603)(0.810,-0.557)(0.866,-0.510)(0.919,-0.464)(0.970,-0.417)(1.017,-0.371)(1.062,-0.325)(1.104,-0.279)(1.143,-0.235)(1.179,-0.191)(1.212,-0.149)(1.243,-0.107)(1.272,-0.067)(1.298,-0.028)(1.322,0.010)(1.344,0.046)(1.363,0.082)(1.381,0.116)(1.398,0.149)(1.412,0.181)(1.426,0.212)(1.437,0.241)(1.448,0.270)(1.457,0.297)(1.466,0.324)(1.473,0.350)(1.479,0.374)(1.485,0.398)(1.489,0.421)(1.493,0.444)(1.496,0.465)(1.499,0.486)(1.500,0.506)(1.502,0.526)(1.503,0.545)(1.503,0.564)};
\draw[brown,thick] plot coordinates {(1.112,0.492)(1.111,0.530)(1.110,0.565)(1.108,0.596)(1.105,0.625)(1.102,0.650)(1.099,0.671)(1.096,0.690)(1.093,0.705)(1.091,0.716)(1.089,0.724)(1.087,0.728)(1.087,0.729)(1.088,0.726)(1.090,0.720)(1.094,0.710)(1.100,0.697)(1.107,0.681)(1.117,0.662)(1.128,0.640)(1.142,0.616)(1.157,0.591)(1.173,0.565)(1.191,0.539)(1.209,0.513)(1.226,0.490)(1.243,0.468)(1.259,0.450)(1.271,0.435)(1.281,0.425)(1.286,0.420)(1.285,0.420)(1.279,0.426)(1.267,0.437)(1.247,0.453)(1.219,0.475)(1.184,0.502)(1.140,0.533)(1.087,0.568)(1.026,0.606)(0.957,0.648)(0.879,0.691)(0.793,0.736)(0.701,0.782)(0.602,0.827)(0.499,0.871)(0.392,0.914)(0.282,0.955)(0.172,0.992)(0.062,1.026)(-0.045,1.056)(-0.148,1.083)(-0.247,1.105)(-0.339,1.123)(-0.423,1.138)(-0.499,1.149)(-0.566,1.157)(-0.622,1.162)(-0.668,1.165)(-0.702,1.166)(-0.726,1.167)(-0.738,1.166)(-0.739,1.166)(-0.729,1.167)(-0.708,1.169)(-0.679,1.173)(-0.643,1.178)(-0.600,1.185)(-0.554,1.194)(-0.507,1.205)(-0.459,1.217)(-0.414,1.230)(-0.372,1.243)(-0.335,1.256)(-0.303,1.267)(-0.277,1.278)(-0.256,1.287)(-0.241,1.293)(-0.232,1.298)(-0.228,1.300)(-0.229,1.300)(-0.234,1.296)(-0.243,1.291)(-0.256,1.282)(-0.272,1.271)(-0.291,1.256)(-0.313,1.239)(-0.338,1.219)(-0.364,1.195)(-0.393,1.169)(-0.423,1.139)(-0.455,1.107)(-0.488,1.071)(-0.522,1.032)(-0.557,0.990)(-0.592,0.945)(-0.628,0.897)(-0.664,0.847)(-0.700,0.793)(-0.735,0.737)(-0.770,0.679)(-0.803,0.619)(-0.836,0.557)(-0.867,0.493)(-0.897,0.429)(-0.925,0.363)(-0.952,0.297)(-0.976,0.231)(-0.998,0.165)(-1.018,0.100)(-1.036,0.036)(-1.052,-0.026)(-1.066,-0.087)(-1.078,-0.147)(-1.088,-0.204)(-1.096,-0.259)(-1.102,-0.311)(-1.107,-0.360)(-1.110,-0.407)(-1.111,-0.451)(-1.112,-0.492)(-1.111,-0.530)(-1.110,-0.565)(-1.108,-0.596)(-1.105,-0.625)(-1.102,-0.650)(-1.099,-0.671)(-1.096,-0.690)(-1.093,-0.705)(-1.091,-0.716)(-1.089,-0.724)(-1.087,-0.728)(-1.087,-0.729)(-1.088,-0.726)(-1.090,-0.720)(-1.094,-0.710)(-1.100,-0.697)(-1.107,-0.681)(-1.117,-0.662)(-1.128,-0.640)(-1.142,-0.616)(-1.157,-0.591)(-1.173,-0.565)(-1.191,-0.539)(-1.209,-0.513)(-1.226,-0.490)(-1.243,-0.468)(-1.259,-0.450)(-1.271,-0.435)(-1.281,-0.425)(-1.286,-0.420)(-1.285,-0.420)(-1.279,-0.426)(-1.267,-0.437)(-1.247,-0.453)(-1.219,-0.475)(-1.184,-0.502)(-1.140,-0.533)(-1.087,-0.568)(-1.026,-0.606)(-0.957,-0.648)(-0.879,-0.691)(-0.793,-0.736)(-0.701,-0.782)(-0.602,-0.827)(-0.499,-0.871)(-0.392,-0.914)(-0.282,-0.955)(-0.172,-0.992)(-0.062,-1.026)(0.045,-1.056)(0.148,-1.083)(0.247,-1.105)(0.339,-1.123)(0.423,-1.138)(0.499,-1.149)(0.566,-1.157)(0.622,-1.162)(0.668,-1.165)(0.702,-1.166)(0.726,-1.167)(0.738,-1.166)(0.739,-1.166)(0.729,-1.167)(0.708,-1.169)(0.679,-1.173)(0.643,-1.178)(0.600,-1.185)(0.554,-1.194)(0.507,-1.205)(0.459,-1.217)(0.414,-1.230)(0.372,-1.243)(0.335,-1.256)(0.303,-1.267)(0.277,-1.278)(0.256,-1.287)(0.241,-1.293)(0.232,-1.298)(0.228,-1.300)(0.229,-1.300)(0.234,-1.296)(0.243,-1.291)(0.256,-1.282)(0.272,-1.271)(0.291,-1.256)(0.313,-1.239)(0.338,-1.219)(0.364,-1.195)(0.393,-1.169)(0.423,-1.139)(0.455,-1.107)(0.488,-1.071)(0.522,-1.032)(0.557,-0.990)(0.592,-0.945)(0.628,-0.897)(0.664,-0.847)(0.700,-0.793)(0.735,-0.737)(0.770,-0.679)(0.803,-0.619)(0.836,-0.557)(0.867,-0.493)(0.897,-0.429)(0.925,-0.363)(0.952,-0.297)(0.976,-0.231)(0.998,-0.165)(1.018,-0.100)(1.036,-0.036)(1.052,0.026)(1.066,0.087)(1.078,0.147)(1.088,0.204)(1.096,0.259)(1.102,0.311)(1.107,0.360)(1.110,0.407)(1.111,0.451)(1.112,0.492)};
\draw[magenta,very thick] (0,0) ellipse (.6569 and .6265);
\node at (3.15,-.2){\small mm};
\end{tikzpicture}

\smallskip

{\footnotesize Free flight, for the 3 branches, and second sound, which is the small ellipse in the middle.}
\end{center}

When the temperature is not low, the energies $\omega$ are arbitrary functions of $k$, and by neglecting the boundary of the Brillouin zone we have $E[v_as_b]=\delta_{ab}S/C$, with $S,C$ being the entropy and the heat capacity \cite{mas}. Thus $c(e)^2=(S/C)^2\left<M^{-1}e,e\right>$, which is the analogue of the formula of Landau for helium, and at low temperatures we have $S/C=1/3$.

\section{Comparison with the Debye speed}

In many papers the speed of second sound is estimated by $c_D/\sqrt3$, which is the exact value when all the speeds of sound are equal. It was noticed in \cite{mas} that the true speed is smaller for bismuth, by up to $20\%$, and for the hexagonal crystals of helium too, and we will prove here a general result of this type. In dimension $d$ the Debye speed $c_D$ is defined by $c_D^{-d}$ being the average of $c_j(n)^{-d}$, over the branches and the directions, and it is given by the heat capacity. The comparison is as follows:

\begin{theorem}
Assume that the momentum is conserved, let $w(e)=E[(v\cdot e)^2]^{1/2}$, and let $c_1,\ldots,c_d$ be the speeds of second sound on the principal axes of the ellipsoid.
\begin{enumerate}
\item We have $c(e)\leq w(e)$, with equality precisely when $v\cdot e$ is a linear combination of $s_1,\ldots,s_d$.

\item We have $c_1^{-2}+\ldots+c_d^{-2}=d^2E[|s|^2]\geq d^2/c_D^2$, with equality precisely when all the speeds of sound are equal.

\item In particular, the smallest speed of second sound satisfies $c\leq c_D/\sqrt{d}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) We have $c(e)=||P_su||\leq||u||=w(e)$, with equality when $P_su=u$.

(2) The numbers $c_i^2$ are the eigenvalues of $M^{-1}/d^2$, so the sum in the statement is $d^2Tr(M)=d^2E[|s|^2]$. Now if we denote by $\left<\,\right>$ the average over branches and directions, with equal weights, we have $|s|=1/c_j(n)$, and so, by the inequality between the power means:
$$E[|s|^2]=\frac{\left<c^{-d-2}\right>}{\left<c^{-d}\right>}\geq\left<c^{-d}\right>^{2/d}=\frac{1}{c_D^2}$$

Here the equality holds precisely when $c_j(n)$ is constant.

(3) This follows from (2), because the biggest of the numbers $c_i^{-2}$ is at least $d/c_D^2$.
\end{proof}

As an example, for the hexagonal crystals of helium the speeds in \cite{mas} are 141, 141 and 159 m/s, and the square root of the harmonic mean of their squares is 146 m/s, while $c_D/\sqrt3$ is 163 m/s. For cubic crystals the speed of second sound does not depend on the direction, so we have $c\leq c_D/\sqrt3$, in all the directions. In the isotropic case, with speeds $c_T,c_T,c_L$, this can be seen on the following picture, made by using the formula of $c$ from the previous section:

\begin{center}
\begin{tikzpicture}[xscale=3,yscale=18]
\draw[->] (1,.84)--(4.25,.84) node[right]{\small $c_L/c_T$};
\draw[->] (1,.84)--(1,1.02) node[above]{\small $\sqrt3c/c_D$};
\foreach \x in {1,2,3,4} \draw (\x,.843)--(\x,.837) node[below]{\small \x};
\foreach \y in {.85,.9,.95,1} \draw (1.015,\y)--(.985,\y) node[left]{\small \y};
\draw[dashed] (1,1)--(4.1,1);
\draw[magenta,very thick] plot coordinates {(1.000,1.000)(1.075,0.997)(1.150,0.991)(1.225,0.982)(1.300,0.973)(1.375,0.964)(1.450,0.955)(1.525,0.947)(1.600,0.939)(1.675,0.933)(1.750,0.927)(1.825,0.922)(1.900,0.917)(1.975,0.913)(2.050,0.909)(2.125,0.906)(2.200,0.903)(2.275,0.901)(2.350,0.898)(2.425,0.896)(2.500,0.895)(2.575,0.893)(2.650,0.891)(2.725,0.890)(2.800,0.889)(2.875,0.888)(2.950,0.887)(3.025,0.886)(3.100,0.885)(3.175,0.884)(3.250,0.884)(3.325,0.883)(3.400,0.882)(3.475,0.882)(3.550,0.881)(3.625,0.881)(3.700,0.880)(3.775,0.880)(3.850,0.880)(3.925,0.879)(4.000,0.879)};
\fill[blue] (2.2,.8503) circle(.018 and .003) node[right]{\small bismuth};
\end{tikzpicture}

\smallskip

{\footnotesize The speed of second sound in an isotropic solid, compared with $c_D/\sqrt3$. The point is the harmonic mean for bismuth, which is not isotropic, with its position on the horizontal axis having no meaning.}
\end{center}

The program {\tt bounds.py} tests the theorem on 200 random crystals, without symmetry, with elastic constants given by random positive matrices. In all the cases the difference $w(e)^2-c(e)^2$ is strictly positive, as a quadratic form in $e$, and the harmonic mean of $c_1^2,c_2^2,c_3^2$ is smaller than $c_D^2/3$, by a factor which is at least 1.17.

Let us discuss now bismuth. By using the constants at 4.2 K we have, in km/s:
\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
&$c$&$w$&$c_D/\sqrt3$\\
\hline
trigonal axis&0.626&0.742&0.760\\
\hline
orthogonal directions&0.657&0.834&0.760\\
\hline
\end{tabular}
\end{center}

The square root of the harmonic mean in (2) is 0.646, which is well below 0.760. In the experiment \cite{ndy}, the speed is $0.78\pm0.05$, along the trigonal, binary and bisectrix axes, which are principal axes, and the theoretical value given there is $c_D/\sqrt3$, with $c_D$ coming from the Debye temperature. By the above theorem, when the energy and the momentum are the only conserved quantities, the speed cannot be $c_D/\sqrt3$ along all these axes, for any anisotropic crystal. The theorem alone does not exclude the whole interval given by the error bars, but the speeds coming from the elastic constants are outside it. Our computations are for very low temperatures, but the dispersion, which bends the energies down, should not help.

Let us discuss now the number $w(e)$. In the isotropic case, in dimension 3, we have
$$c^2=\frac{1}{3}\cdot\frac{S_3}{S_5}\quad,\quad w^2=\frac{1}{3}\cdot\frac{S_1}{S_3}$$
and these are the drifting and the driftless speeds from \cite{sen}, at low temperatures. The second one appears when all the phonons relax with the same constant rate, with no momentum being conserved, and in \cite{sen} it is explained why it is not the correct speed when the momentum is conserved. It is mentioned there as well that the driftless speed is typically bigger, by a factor of about 2 for graphene. The above result shows that this is always the case, without assuming that the crystal is isotropic, and it says when we have equality. For many cubic crystals the 2 speeds were computed by Varshni and Konti \cite{vko}, with the difference being of $4$--$16\%$.

Regarding now the computations in \cite{mar}, the square of the drift speed there is defined as $\sum_\nu C_\nu v_\nu^2/\sum_\nu C_\nu$, with $v_\nu$ being the component of the velocity in the given direction, so this is the driftless speed $w(e)$, at a finite temperature. By (1) this is an upper bound for the speed of second sound. The value 0.770 found there, along the binary axis and at 3 K, should be compared with our 0.834, which corresponds to the temperature 0. It depends on the direction more than second sound does, and this could explain the disagreement with the experiment which was noticed there.

\section{Spreading of a heat pulse}

We discuss now the heat pulses, for an arbitrary crystal, where the momentum is conserved or not. The temperature $T(x,t)$ is not always positive, but the following notion makes sense:

\begin{definition}
The mean square distance of a pulse, in the direction $e$, is the number
$$m(t)=\int x^2T(x,t)dx=-\frac{\partial^2T(q,t)}{\partial q^2}\Big|_{q=0}$$
where at time $0$ the heat is on the plane $x=0$, with total energy $1$.
\end{definition}

Since $u$ is bounded, the heat moves with finite speed, and there is no problem with this integral. In the diffusive case we have $m(t)=2\alpha t$, and if the heat moves with speeds $\pm c$ then $m(t)=c^2t^2$. In general, we have the following result, where (1) is the formula of Liu et al.\ \cite{lhl}, valid in linear response, with $\left<e^{-r\Omega}u,u\right>$ being the correlation of the heat current:

\begin{theorem}
For any crystal, and for any direction $e$, the following happen:
\begin{enumerate}
\item We have $m(t)=2\int_0^t(t-r)\left<e^{-r\Omega}u,u\right>dr$.

\item The function $m(t)/t^2$ is decreasing, strictly unless $\Omega u=0$, starts at $w(e)^2$, and converges to $||P_0u||^2$, with $P_0$ being the projection on the kernel of $\Omega$.

\item When the momentum is conserved, the limit is $c(e)^2$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) We expand $e^{-t(\Omega+iqu)}$ in powers of $q$. Since $\Omega1=0$, the coefficient of $q^2$ in $T(q,t)$ is
$$-\int_0^t\int_0^{t_2}\left<e^{-(t_2-t_1)\Omega}u,u\right>dt_1dt_2=-\int_0^t(t-r)\left<e^{-r\Omega}u,u\right>dr$$
and by multiplying by $-2$ we obtain the formula in the statement.

(2) With $r=ty$ the formula in (1) becomes
$$\frac{m(t)}{t^2}=2\int_0^1(1-y)\left<e^{-ty\Omega}u,u\right>dy$$
and the function $t\to\left<e^{-ty\Omega}u,u\right>$ is decreasing, from $||u||^2=w(e)^2$ to $||P_0u||^2$, and strictly when $\Omega u\neq0$, because $\left<e^{-r\Omega}u,u\right>$ is an average of the functions $e^{-r\lambda}$ with $\lambda\geq0$.

(3) Here the kernel is $K$, and $P_Ku=P_su$, because $\left<u,1\right>=0$.
\end{proof}

Thus any pulse starts by spreading with speed $w(e)$, and the collisions which conserve the momentum can only slow it down to $c(e)$, whatever the details. In other words, a pulse is driftless at the beginning, and becomes drifting later. In the model of Callaway everything is explicit:

\begin{theorem}
In the model of Callaway, with $a=(1-\rho)\gamma$, we have
$$m(t)=2c(e)^2h_a(t)+2(w(e)^2-c(e)^2)h_\gamma(t)\quad,\quad h_a(t)=\int_0^t(t-r)e^{-ar}dr$$
and the following estimate holds, at any time $t>0$:
$$-\frac{(1-\rho)\gamma t}{3}c(e)^2\leq\frac{m(t)}{t^2}-c(e)^2\leq\frac{2(w(e)^2-c(e)^2)}{\gamma t}$$
Thus the pulse spreads with the speed of second sound when $1/\gamma<<t<<1/((1-\rho)\gamma)$.
\end{theorem}

\begin{proof}
We have $\Omega P_su=aP_su$ and $\Omega(u-P_su)=\gamma(u-P_su)$, because $u$ is orthogonal to 1. Thus $\left<e^{-r\Omega}u,u\right>=c(e)^2e^{-ar}+(w(e)^2-c(e)^2)e^{-\gamma r}$, and we obtain the formula in the statement. Regarding the estimate, we have $h_a(t)\leq t^2/2$ and $h_\gamma(t)\leq t/\gamma$, which gives the upper bound. Also, since $e^{-ar}\geq1-ar$ we have $h_a(t)\geq t^2/2-at^3/6$, which gives the lower bound.
\end{proof}

At long times we have $h_a(t)\simeq t/a$, and we obtain the diffusivity $\alpha=c(e)^2/a+(w(e)^2-c(e)^2)/\gamma$, which for $\rho=1$ is infinite. The program {\tt spreading.py} checks the formula of $m(t)$, by computing $T(q,t)$ for a crystal with 288 modes. Here is $m(t)^{1/2}/t$ for bismuth, along the trigonal axis, as a function of $\gamma t$:

\begin{center}
\begin{tikzpicture}[xscale=2.6,yscale=6.2]
\draw[->] (-1,0)--(3.15,0) node[right]{\small $\gamma t$};
\draw[->] (-1,0)--(-1,.86) node[above]{\small km/s};
\foreach \x/\l in {-1/0.1,0/1,1/10,2/100,3/1000} \draw (\x,.012)--(\x,-.012) node[below]{\small \l};
\foreach \y in {.2,.4,.6,.8} \draw (-.98,\y)--(-1.02,\y) node[left]{\small \y};
\draw[dashed] (-1,.7425)--(3,.7425) node[right]{\small $w$};
\draw[dashed] (-1,.6265)--(3,.6265) node[right]{\small $c$};
\draw[brown,thick] plot coordinates {(-1.000,0.730)(-0.933,0.728)(-0.867,0.726)(-0.800,0.723)(-0.733,0.720)(-0.667,0.717)(-0.600,0.713)(-0.533,0.708)(-0.467,0.703)(-0.400,0.696)(-0.333,0.689)(-0.267,0.681)(-0.200,0.672)(-0.133,0.662)(-0.067,0.650)(0.000,0.637)(0.067,0.622)(0.133,0.606)(0.200,0.589)(0.267,0.570)(0.333,0.549)(0.400,0.528)(0.467,0.505)(0.533,0.481)(0.600,0.457)(0.667,0.432)(0.733,0.408)(0.800,0.384)(0.867,0.360)(0.933,0.337)(1.000,0.315)(1.067,0.294)(1.133,0.274)(1.200,0.255)(1.267,0.238)(1.333,0.221)(1.400,0.205)(1.467,0.191)(1.533,0.177)(1.600,0.164)(1.667,0.152)(1.733,0.141)(1.800,0.131)(1.867,0.122)(1.933,0.113)(2.000,0.104)(2.067,0.097)(2.133,0.090)(2.200,0.083)(2.267,0.077)(2.333,0.071)(2.400,0.066)(2.467,0.061)(2.533,0.057)(2.600,0.053)(2.667,0.049)(2.733,0.045)(2.800,0.042)(2.867,0.039)(2.933,0.036)(3.000,0.033)};
\draw[blue,thick] plot coordinates {(-1.000,0.738)(-0.933,0.737)(-0.867,0.737)(-0.800,0.736)(-0.733,0.735)(-0.667,0.733)(-0.600,0.732)(-0.533,0.730)(-0.467,0.728)(-0.400,0.726)(-0.333,0.723)(-0.267,0.721)(-0.200,0.717)(-0.133,0.714)(-0.067,0.709)(0.000,0.705)(0.067,0.699)(0.133,0.694)(0.200,0.687)(0.267,0.680)(0.333,0.673)(0.400,0.665)(0.467,0.656)(0.533,0.647)(0.600,0.637)(0.667,0.626)(0.733,0.615)(0.800,0.603)(0.867,0.591)(0.933,0.577)(1.000,0.563)(1.067,0.548)(1.133,0.532)(1.200,0.515)(1.267,0.497)(1.333,0.478)(1.400,0.459)(1.467,0.438)(1.533,0.417)(1.600,0.395)(1.667,0.374)(1.733,0.352)(1.800,0.331)(1.867,0.311)(1.933,0.291)(2.000,0.272)(2.067,0.253)(2.133,0.236)(2.200,0.220)(2.267,0.205)(2.333,0.190)(2.400,0.177)(2.467,0.164)(2.533,0.152)(2.600,0.141)(2.667,0.131)(2.733,0.122)(2.800,0.113)(2.867,0.105)(2.933,0.097)(3.000,0.090)};
\draw[blue,thick] plot coordinates {(-1.000,0.739)(-0.933,0.738)(-0.867,0.738)(-0.800,0.737)(-0.733,0.736)(-0.667,0.735)(-0.600,0.734)(-0.533,0.732)(-0.467,0.731)(-0.400,0.729)(-0.333,0.727)(-0.267,0.725)(-0.200,0.722)(-0.133,0.719)(-0.067,0.716)(0.000,0.713)(0.067,0.709)(0.133,0.705)(0.200,0.700)(0.267,0.695)(0.333,0.690)(0.400,0.685)(0.467,0.680)(0.533,0.674)(0.600,0.669)(0.667,0.664)(0.733,0.658)(0.800,0.653)(0.867,0.648)(0.933,0.644)(1.000,0.639)(1.067,0.634)(1.133,0.630)(1.200,0.626)(1.267,0.621)(1.333,0.616)(1.400,0.611)(1.467,0.606)(1.533,0.600)(1.600,0.594)(1.667,0.587)(1.733,0.580)(1.800,0.571)(1.867,0.562)(1.933,0.552)(2.000,0.540)(2.067,0.528)(2.133,0.514)(2.200,0.499)(2.267,0.483)(2.333,0.465)(2.400,0.447)(2.467,0.427)(2.533,0.407)(2.600,0.386)(2.667,0.366)(2.733,0.345)(2.800,0.324)(2.867,0.304)(2.933,0.285)(3.000,0.266)};
\draw[magenta,very thick] plot coordinates {(-1.000,0.739)(-0.933,0.738)(-0.867,0.738)(-0.800,0.737)(-0.733,0.736)(-0.667,0.735)(-0.600,0.734)(-0.533,0.733)(-0.467,0.731)(-0.400,0.730)(-0.333,0.728)(-0.267,0.725)(-0.200,0.723)(-0.133,0.720)(-0.067,0.717)(0.000,0.714)(0.067,0.710)(0.133,0.706)(0.200,0.702)(0.267,0.697)(0.333,0.692)(0.400,0.688)(0.467,0.683)(0.533,0.678)(0.600,0.673)(0.667,0.668)(0.733,0.664)(0.800,0.659)(0.867,0.656)(0.933,0.652)(1.000,0.649)(1.067,0.646)(1.133,0.644)(1.200,0.641)(1.267,0.639)(1.333,0.638)(1.400,0.636)(1.467,0.635)(1.533,0.634)(1.600,0.633)(1.667,0.632)(1.733,0.631)(1.800,0.630)(1.867,0.630)(1.933,0.629)(2.000,0.629)(2.067,0.629)(2.133,0.628)(2.200,0.628)(2.267,0.628)(2.333,0.628)(2.400,0.628)(2.467,0.627)(2.533,0.627)(2.600,0.627)(2.667,0.627)(2.733,0.627)(2.800,0.627)(2.867,0.627)(2.933,0.627)(3.000,0.627)};
\node[brown] at (.62,.38){\small $\rho=0$};
\node[blue] at (1.45,.38){\small $0.9$};
\node[blue] at (2.45,.45){\small $0.99$};
\node[magenta] at (2.3,.68){\small $\rho=1$};
\end{tikzpicture}

\smallskip

{\footnotesize The speed at which the heat spreads in bismuth. Second sound is the passage near the lower dashed line.}
\end{center}

We can see on this picture that for $\rho=0.9$ there is no true plateau. For having one we need $1-\rho$ to be quite small, and for instance, in order to have both errors in the above theorem smaller than $10\%$ of $c(e)^2$, we need $\gamma t\geq8.1$ and $(1-\rho)\gamma t\leq0.3$ along the trigonal axis, and so $\rho\geq0.963$.

\section{The pulses at long times}

The mean square distance does not say how the pulse looks like. We discuss this now for $\rho=1$, when there is no diffusion. Let us first compute the damping:

\begin{proposition}
In the model of Callaway with $\rho=1$, the modes in Theorem 4.1 (1) are $\pm iqc(e)-q^2G/\gamma+O(q^3)$, with
$$G=\frac{1}{2}\left(w(e)^2+\frac{E[u^2(P_su)^2]}{c(e)^2}-2c(e)^2\right)$$
and we have $G>0$, unless $u=c(e)$ almost everywhere on the set where $P_su\neq-c(e)$.
\end{proposition}

\begin{proof}
On the orthogonal of $K$ we have $\Omega=\gamma$, so $D=||\eta||^2/\gamma$, with $\eta$ being orthogonal to $\chi$, and $u\chi=c(e)\chi+\eta$. Thus $||\eta||^2=||u\chi||^2-c(e)^2$, and since $u^2P_su$ is odd, we have
$$||u\chi||^2=\frac{1}{2}E\left[u^2\left(1+\frac{P_su}{c(e)}\right)^2\right]=\frac{1}{2}\left(w(e)^2+\frac{E[u^2(P_su)^2]}{c(e)^2}\right)$$
which gives the formula. If $\eta=0$ then $u=c(e)$ where $\chi\neq0$, which gives the last assertion.
\end{proof}

In the isotropic case, with one speed of sound equal to 1, in dimension 3, we have $G=(1/3+3/5-2/3)/2=2/15$. For bismuth we obtain $G=0.261$ along the trigonal axis, and $G=0.336$ in the directions orthogonal to it, in km$^2$/s$^2$. Now let us go back to the pulses. We will use the fact that the law of $u$ has no atoms, which holds by Proposition 2.2. The method is the usual one for the linear Boltzmann equation \cite{epi}, and since there are only finitely many conserved quantities, and no small rates, we obtain a uniform estimate:

\begin{theorem}
In the model of Callaway with $\rho=1$, assume that the heat is deposited at time $0$ with a profile $\varphi(x)$ of integral $1$, whose Fourier transform is integrable. Then
$$\sqrt{t}\cdot\sup_x\left|T(x,t)-\frac{g_t(x-c(e)t)+g_t(x+c(e)t)}{2}\right|\to0$$
for $t\to\infty$, with $g_t$ being the Gaussian density with variance $2Gt/\gamma$.
\end{theorem}

\begin{proof}
We must estimate the integral over $q$ of the difference between the Fourier transforms, which are $\widehat\varphi(q)T(q,t)$ and $\cos(qc(e)t)e^{-q^2Gt/\gamma}$, and show that it is $o(t^{-1/2})$.

{\em Step 1.} For $|q|\leq\varepsilon$ we use the modes of Theorem 4.1. The rest of the spectrum contributes with $O(e^{-\gamma t/2})$. The 2 modes of second sound contribute with $e^{\pm iqc(e)t-q^2Gt/\gamma+O(q^3t)}(1+O(q))/2$, because $\left<1,\chi\right>=1/\sqrt2$, and after the change of variables $q=y/\sqrt{t}$ we obtain the main term, by dominated convergence, with $G>0$ because there are no atoms. The other $d-1$ modes are treated together, because their eigenvalues can be equal. They start with vectors $\zeta\in span(s_1,\ldots,s_d)$ orthogonal to $P_su$, which are orthogonal to 1, so they contribute with $O(q^2)$ times an exponential. At the second order, the exponent is given by $-q^2||u\zeta-P_K(u\zeta)||^2/\gamma$. We have $\left<u\zeta,1\right>=\left<\zeta,P_su\right>=0$, and $\left<u\zeta,s_a\right>=0$ by parity, so $P_K(u\zeta)=0$, and $u\zeta\neq0$, because $u\neq0$ almost everywhere. Thus these modes contribute with $O(q^2e^{-\delta q^2t})$, whose integral is $O(t^{-3/2})$.

{\em Step 2.} For $|q|\geq\varepsilon$ we show that $T(q,t)=O(e^{-\delta t})$, uniformly in $q$, and this will finish the proof, because $\widehat\varphi$ is integrable. Consider the operator $R_q(s)=P_K(s+\gamma+iqu)^{-1}P_K$ on $K$, for $Re(s)>-\gamma$. The modes are the solutions of $\det(1-\gamma R_q(s))=0$. Since there are no atoms, $|Im(s)+qu|$ is large outside a set of small measure, when $|q|+|s|$ is large, uniformly over $Re(s)\geq-\gamma/2$, and so $R_q(s)\to0$. So, the modes with $|q|\geq\varepsilon$ and $Re(s)\geq-\gamma/2$ stay in a compact set. None of them has $Re(s)\geq0$, because for an eigenvector $f$ we would have $\left<\Omega f,f\right>=0$, so $f\in K$ and $(iqu+s)f=0$, which means that $u$ is constant on a set of positive measure. Thus there is $\delta>0$ such that there are no modes with $|q|\geq\varepsilon$ and $Re(s)\geq-\delta$, and $(1-\gamma R_q(s))^{-1}$ is bounded there.

{\em Step 3.} On the line $Re(s)=-\delta$, the Laplace transform of $T(q,t)$ is $\left<R_q(s)(1-\gamma R_q(s))^{-1}1,1\right>$, and after subtracting $\left<R_q(s)1,1\right>$, which corresponds to the free flight and gives $O(e^{-\gamma t})$, what remains is bounded by a constant times $||R_q(s)||^2$. By Plancherel, the integral of $|E[\phi(s+\gamma+iqu)^{-1}]|^2$ over this line is at most $\pi||\phi||^2/(\gamma-\delta)$, uniformly in $q$. Thus the inverse Laplace transform is $O(e^{-\delta t})$, as claimed.
\end{proof}

So, if the other face is at distance $L$, with $\gamma L/c(e)$ large, the heat arrives at time $L/c(e)$, with an error of order $\sqrt{L}$. This is the width of the pulse, and not the error for its maximum, which is much smaller, as we will see now.

\section{The arrival of second sound}

We compute now the position of the maximum, at the next order. We keep the model of Callaway with $\rho=1$, and we assume that $e$ is the direction of a rotation axis of the crystal, of any order $\geq2$. By symmetry $P_su$ is then a multiple of $s\cdot e$, and the components of $s$ orthogonal to $e$ are not seen by the temperature. We write $c,w$ for $c(e),w(e)$, and we use the following notations:
$$\xi=\frac{P_su}{c}\quad,\quad\chi=\frac{1+\xi}{\sqrt2}\quad,\quad F=E[u^2\xi^2]$$

The function $\chi^2$ is positive, with average 1, and it describes how the energy is distributed over the phonons, in second sound moving in the direction $e$. With respect to it the velocity $u$ has average $c$, and its variance is the number $G$ from Proposition 7.1. At the next order we have:

\begin{proposition}
The modes of second sound satisfy, for $q\to0$,
$$\pm i\left(qc+\frac{\kappa q^3}{\gamma^2}\right)-\frac{Gq^2}{\gamma}+O(q^4)\quad,\quad\kappa=-E\left[(u-c)^3\chi^2\right]-\frac{(w^2-F)^2}{8c}$$
so the waves of second sound with wavelength $2\pi/q$ have speed $c+\kappa q^2/\gamma^2+O(q^4)$.
\end{proposition}

\begin{proof}
We can assume $\gamma=1$. Let $Q=1-P_K$. By eliminating the component orthogonal to $K$, the modes $p$ are the numbers such that $p$ is an eigenvalue of the following operator on $K$:
$$-iqP_KuP_K-q^2P_KuQ(1+p+iqQuQ)^{-1}QuP_K$$

With $\chi_\pm=(1\pm\xi)/\sqrt2$ the first term is diagonal, with eigenvalues $\mp iqc$. For $p=-iqc+O(q^2)$ we expand the second term up to order $q^3$, and it becomes $-q^2(1+iqc)B+iq^3C$, with $B=P_KuQuP_K$ and $C=P_KuQuQuP_K$. On the vector $\chi_+=\chi$ we have, with $\eta=Qu\chi=(u-c)\chi$:
$$\left<B\chi,\chi\right>=||\eta||^2=G\quad,\quad\left<C\chi,\chi\right>=\left<u\eta,\eta\right>=E[(u-c)^3\chi^2]+cG$$

We must take into account as well the coefficient of $B$ between $\chi_+$ and $\chi_-$, which is
$$\left<(u-c)\chi_+,(u+c)\chi_-\right>=\frac{1}{2}E[(u^2-c^2)(1-\xi^2)]=\frac{w^2-F}{2}$$
and which contributes at the second order with $q^4(w^2-F)^2/4$, divided by the difference $-2iqc$ of the eigenvalues. By adding everything, the coefficient of $iq^3$ is $-cG+\left<C\chi,\chi\right>+(w^2-F)^2/(8c)=-\kappa$, as claimed. The other mode is the complex conjugate, and the next term in the imaginary part has order $q^5$, because this is an odd function of $q$.
\end{proof}

Here are, for bismuth, the speeds of the waves of second sound, for $q\leq2\gamma$, computed by {\tt advance.py}. In the 2 cases we have $\kappa/c^3=0.476$ and $0.400$, so the short waves are faster:

\begin{center}
\begin{tikzpicture}[xscale=4,yscale=13]
\draw[->] (0,.58)--(2.15,.58) node[right]{\small $q/\gamma$};
\draw[->] (0,.58)--(0,.85) node[above]{\small km/s};
\foreach \x in {.5,1,1.5,2} \draw (\x,.586)--(\x,.574) node[below]{\small \x};
\foreach \y in {.6,.65,.7,.75,.8} \draw (.02,\y)--(-.02,\y) node[left]{\small \y};
\draw[blue,very thick] plot coordinates {(0.000,0.657)(0.050,0.657)(0.100,0.658)(0.150,0.659)(0.200,0.661)(0.250,0.663)(0.300,0.666)(0.350,0.669)(0.400,0.672)(0.450,0.676)(0.500,0.679)(0.550,0.683)(0.600,0.687)(0.650,0.692)(0.700,0.696)(0.750,0.701)(0.800,0.706)(0.850,0.711)(0.900,0.716)(0.950,0.721)(1.000,0.726)(1.050,0.731)(1.100,0.736)(1.150,0.741)(1.200,0.746)(1.250,0.751)(1.300,0.755)(1.350,0.760)(1.400,0.764)(1.450,0.768)(1.500,0.772)(1.550,0.775)(1.600,0.779)(1.650,0.782)(1.700,0.785)(1.750,0.788)(1.800,0.790)(1.850,0.793)(1.900,0.795)(1.950,0.797)(2.000,0.799)};
\draw[magenta,very thick] plot coordinates {(0.000,0.626)(0.050,0.627)(0.100,0.628)(0.150,0.629)(0.200,0.631)(0.250,0.633)(0.300,0.636)(0.350,0.639)(0.400,0.643)(0.450,0.647)(0.500,0.651)(0.550,0.655)(0.600,0.659)(0.650,0.663)(0.700,0.668)(0.750,0.672)(0.800,0.676)(0.850,0.681)(0.900,0.685)(0.950,0.689)(1.000,0.693)(1.050,0.697)(1.100,0.701)(1.150,0.705)(1.200,0.709)(1.250,0.712)(1.300,0.715)(1.350,0.719)(1.400,0.722)(1.450,0.725)(1.500,0.728)(1.550,0.731)(1.600,0.734)(1.650,0.736)(1.700,0.739)(1.750,0.741)(1.800,0.744)(1.850,0.747)(1.900,0.749)(1.950,0.752)(2.000,0.754)};
\node[blue] at (1,.765){\small binary};
\node[magenta] at (1.55,.7){\small trigonal};
\end{tikzpicture}

\smallskip

{\footnotesize The speed of second sound in bismuth, for finite wavelengths, with $q/\gamma$ in $\mu$s/mm.}
\end{center}

Let us go back to the pulses. We describe the heater by a bounded function $f_0$ on the phonons, which is even, invariant under the rotations, and satisfies $E[f_0]=1$. The case $f_0=1$ is the one from the previous section, and for a black body $f_0=|u|/E[|u|]$. The result is as follows:

\begin{theorem}
Assume that the heat is deposited at time $0$ according to $f_0$, with an even and smooth profile $\varphi(x)$, of integral $1$ and with compact support. For $L$ large, the maximum over $t>0$ of the temperature at distance $L$ is reached at a time
$$t_L=\frac{L}{c}-\frac{\delta}{\gamma}+o(1)\quad,\quad\delta=\frac{1}{c}\left(E[f_0u\xi]-c+\frac{w^2-F}{2c}+\frac{G}{c}+\frac{3\kappa}{2G}\right)$$
where the number $\delta$ depends only on the elastic constants, and on $f_0$.
\end{theorem}

\begin{proof}
We can assume $\gamma=1$.

{\em Step 1.} We compute the amplitude of the mode from Proposition 8.1. At the first order, its eigenvector is $\psi=\chi_+-iq(\eta+\frac{w^2-F}{4c}\chi_-)$. The operator $\Omega+iqu$ is symmetric for the bilinear form $(f,g)=E[fg]$, so the amplitude is $(f_0,\psi)(\psi,1)/(\psi,\psi)$. We have $(\psi,\psi)=1+O(q^2)$, and since $f_0$ is even, this gives
$$\frac{1}{2}\left(1-iqA\right)+O(q^2)\quad,\quad A=E[f_0u\xi]-c+\frac{w^2-F}{2c}$$

{\em Step 2.} The estimates in Theorem 7.2 hold with $f_0$ instead of 1, with the same proof. The error terms come from a polynomial times a Gaussian, with $q=y/\sqrt{t}$, and a derivative in $t$ costs a factor $|q|$. The time derivative of the temperature is given by $-iqE[e^{-t(\Omega+iqu)}f_0\cdot u]$, because $\Omega1=0$, and the same proof applies, since $u$ is bounded and $q\widehat\varphi(q)$ is integrable. So, near $t=L/c$ the temperature is given by the mode of second sound moving to the right, up to terms which are smaller than any power of $1/t$. With $X=L-ct$ and $g=g_{2Gt}(X)$ being the Gaussian density of variance $2Gt$, we obtain
$$T(L,t)=\frac{1}{2}\left(1-A\frac{\partial}{\partial X}+\kappa t\frac{\partial^3}{\partial X^3}\right)g+O(t^{-3/2})$$
uniformly for $|X|\leq N\sqrt{t}$, with $N$ fixed, and this can be differentiated in $t$, with error $O(t^{-2})$. Here we used the fact that $\varphi$ is even, so that $\widehat\varphi(q)=1+O(q^2)$.

{\em Step 3.} By Theorem 7.2 the maximum satisfies $|X|\leq N\sqrt{t}$, for $N$ big enough. Here for the small times we use the fact that $T(L,t)$ vanishes before the arrival of the fastest phonons. Now the derivative of $T(L,t)$ vanishes at the maximum, and since the derivative of a Gaussian has only one zero, which is simple, we have $X=O(1)$ there. For such $X$ the logarithm of $2T$ is
$$-\frac{\log(4\pi Gt)}{2}-\frac{X^2}{4Gt}+\frac{AX}{2Gt}+\frac{3\kappa X}{4G^2t}+\ldots$$
and by taking the derivative in $t$, with $X'=-c$, and multiplying by $2Gt/c$, we obtain $X-G/c-A-3\kappa/(2G)=o(1)$, and so $L-ct_L=c\,\delta+o(1)$, as claimed.
\end{proof}

In the isotropic case everything can be computed, and the speeds of sound appear only via the number $w^2/c^2$, which is at least 1 by Theorem 5.1. We have the following result:

\begin{theorem}
For an isotropic crystal in dimension $3$, let $r=w^2/c^2$ and $y=r-1/5$.
\begin{enumerate}
\item When the heater gives the same temperature to all the phonons we have
$$\delta=\frac{5y}{8}-\frac{1}{2}+\frac{24}{25y}\geq2\sqrt{\frac{3}{5}}-\frac{1}{2}$$
and when all the speeds are equal, $\delta=6/5$.

\item For a heater which is a black body, $\delta$ increases by $1/2$.

\item For at most $3$ branches we have $\kappa>0$, so the long waves of second sound are faster than $c$.
\end{enumerate}
\end{theorem}

\begin{proof}
We can assume $c=1$. For the branch $j$ we have $u=c_jz$ and $\xi=3z/c_j$, with $z$ uniform on $[-1,1]$, and $E[c_j^2]=3r$. Thus $F=9/5$ and $E[u^3\xi]=9r/5$, and we obtain
$$G=\frac{1}{2}\left(r-\frac{1}{5}\right)=\frac{y}{2}\quad,\quad\kappa=\frac{7-3r}{10}-\frac{1}{8}\left(r-\frac{9}{5}\right)^2=\frac{1}{8}\left(\frac{59}{25}+\frac{6r}{5}-r^2\right)$$

(1) Here $E[f_0u\xi]=E[u\xi]=1$, and so $\delta=(r-9/5)/2+y/2+3\kappa/y=r-1+3\kappa/y$, which gives the formula in the statement. The estimate follows from $a+b\geq2\sqrt{ab}$, and for $r=1$ we obtain $6/5$.

(2) Here $E[f_0u\xi]=3E[|z|^3]/E[|z|]=3/2$, instead of 1.

(3) We have $\kappa>0$ precisely when $r<(3+2\sqrt{17})/5=2.249\ldots$ On the other hand $r=S_1S_5/S_3^2$, and if the smallest speed is 1, then $S_5\leq S_3$, so $r\leq S_1/S_3$. Now for $a\in[0,1]$ we have $a\leq0.6+2.2a^3$, and by adding this inequality for the other 2 speeds, with $a=1/c_j$, we obtain $S_1\leq2.2S_3$. When there are less branches the proof is the same.
\end{proof}

The same computation gives the effect of a heater pulse which is long. If its profile in time is a Gaussian with standard deviation $\tau$, then the spreading due to the collisions, whose variance is $\sigma^2=2GL/(\gamma c^3)$, must be compared with $\tau^2$. By convolving the above expansion with this Gaussian, for $L$ large and with $\tau$ of order $\sigma$, the advance becomes
$$\frac{1}{\gamma}\left(\delta-\frac{\tau^2}{\sigma^2+\tau^2}\left(\frac{3G}{c^2}+\frac{3\kappa}{2cG}\right)\right)$$
up to smaller terms, and this decreases with $\tau$, when $2G^2+c\kappa>0$. For bismuth, with a heater which is a black body, we obtain $\delta=1.95$ along the trigonal axis, and $\delta=1.92$ along the binary axis. The program {\tt checks.py} compares this with the exact solution. Here are the advances in $\mu$s along the trigonal axis, for 3.86 mm, with $\tau=0.1$ $\mu$s:
\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
$\gamma$ ($\mu$s$^{-1}$)&5&10&20&40&80\\
\hline
exact solution&0.358&0.184&0.092&0.045&0.021\\
\hline
formula&0.386&0.191&0.094&0.045&0.021\\
\hline
\end{tabular}
\end{center}

Thus the formula is good already for a few collisions per $\mu$s. For more general collisions, still with a gap above 0, the same method should work, with $\delta/\gamma$ replaced by a time which depends on all the rates, and not only on the elastic constants.

\section{Small heaters and long phonons}

There are 2 important things missing from the above computations. The heater and the thermometer are small, and the phonons of low energy collide less than the other ones. We discuss here these 2 questions, in dimension 3. Let us start with the small heaters, when the temperature is $T(r,t)$, with $r\in\mathbb R^3$. For the gases, the waves coming from a point were studied in detail by Liu and Yu \cite{lyu}. In our case, we have:

\begin{theorem}
In the model of Callaway with $\rho=1$, in dimension $3$, assume that the heat is deposited at time $0$, with the same temperature for all the phonons, and with a smooth profile $\varphi(r)$, of integral $1$ and with compact support. If $e$ is the direction of a rotation axis, the maximum over $t>0$ of $T(Le,t)$ is reached at a time
$$t_L=\frac{L}{c}-\sqrt{\frac{2GL}{\gamma c^3}}+o(\sqrt{L})$$
for $L\to\infty$, with $c=c(e)$, and with $G$ being the number in Proposition 7.1.
\end{theorem}

\begin{proof}
We can assume $\gamma=1$. We denote by $h$ various rapidly decreasing functions.

{\em Step 1.} As in the proof of Theorem 7.2, the wave vectors with $|q|\geq\varepsilon$ give an exponentially small contribution, and this is uniform over the directions $n=q/|q|$, because the law of $v\cdot n$ depends continuously on $n$, and has no atoms, by Proposition 2.2. For $|q|<\varepsilon$ there are 4 modes. Two of them come from the part of $K$ orthogonal to $1$ and to $v\cdot n$. The function $1$ has a component $O(|q|)$ on them, so they contribute to the temperature with $O(|q|^2e^{-\delta|q|^2t})$, whose integral over $\mathbb R^3$ is $O(t^{-5/2})$.

{\em Step 2.} The other 2 modes are second sound, moving in the directions $\pm n$, with amplitudes $\frac{1}{2}+O(|q|)$, and with exponents $\mp i|q|c(n)-|q|^2G(n)+O(|q|^3)$. Everything here is smooth in $n$, and the mode for $-q$ is the conjugate of the one for $q$. So, in polar coordinates $q=\lambda n$, we can let $\lambda\in\mathbb R$, and by using $\int\lambda^2e^{i\lambda X-\lambda^2V/2}d\lambda=-2\pi g''_V(X)$, with $g_V$ being the Gaussian density of variance $V$, second sound appears as a superposition of plane waves:
$$-\frac{1}{8\pi^2}\int_{S^2}g''_{2G(n)t}(r\cdot n-c(n)t)\,dn+O\left(t^{-2}\int_{S^2}h\left(\frac{r\cdot n-c(n)t}{\sqrt{t}}\right)dn\right)$$

Here the error comes from the next terms, which are smaller by a factor $t^{-1/2}$.

{\em Step 3.} We have $|q|c(n)=\left<Qq,q\right>^{1/2}$, with $Q$ being the matrix from Theorem 4.2. With $q=Q^{-1/2}k$ and $r'=Q^{-1/2}r$ the speed becomes 1, the damping becomes $G'=G/c^2$, and there is a factor $\det(Q)^{-1/2}$. Let $R=|r'|$, and for a unit vector $k$ let $z$ be the cosine of its angle with $r'$. When $R<t/2$ everything is small, because $|Rz-t|>t/2$. When $R\geq t/2$, only an interval of length $O(t^{-1/2})$ for $z$ matters, so the error in Step 2 is $O(t^{-5/2})$. For the main term, let $H(z,x)$ be the average of $g'_{2G't}(x)$ over the unit vectors $k$ with given $z$. By integrating by parts we have:
$$\int_{-1}^1\frac{\partial H}{\partial x}(z,Rz-t)dz=\frac{H(1,R-t)-H(-1,-R-t)}{R}-\frac{1}{R}\int_{-1}^1\frac{\partial H}{\partial z}(z,Rz-t)dz$$

Here $\partial H/\partial z$ is bounded by $t^{-1}h(x/\sqrt{t})$, up to the points $z=\pm1$, because the terms of order 1 in the angle with $\pm r'$ disappear when averaging. So the last term is $O(t^{-5/2})$, and the term at $z=-1$ is very small. We obtain
$$T(r,t)=-\frac{\det(Q)^{-1/2}}{4\pi|r'|}\,g'_{2G't}(|r'|-t)+O(t^{-5/2})$$
with $G'$ being taken in the direction $r'$, and with the main term having size $t^{-2}$ near the front.

{\em Step 4.} Let $r=Le$. By symmetry the direction $r'$ corresponds to $n=e$, so $|r'|=L/c$ and $G'=G/c^2$. The temperature vanishes for the times which are smaller than $L$ divided by the maximal speed, up to a constant coming from $\varphi$, so the above error is $O(L^{-5/2})$ for all the times which matter. With $V=2G't$ and $L/c-t=x\sqrt{V}$ the main term is proportional to $xe^{-x^2/2}/V$, and since this function of $x$ has a unique maximum, at $x=1$, the maximum of the temperature is reached for $x\to1$, when $L\to\infty$. Thus $t\simeq L/c$, $V\simeq2GL/c^3$, and $L/c-t=\sqrt{V}(1+o(1))$, as claimed.
\end{proof}

Observe that the same computation works when the temperature is averaged over a small thermometer. Thus the pulse is the derivative of the one from the plane case, with a hot part followed by a cold part, as it was seen for second sound in superfluid helium, with heaters of various sizes \cite{zmu}. The maximum is in advance by the whole width of the pulse, instead of a fraction of it. For a heater of radius $R$, the cold part comes from the edges of the heater, and arrives after a time of about $R^2/(2Lc)$. So, the heater can be regarded as being a plane only when this is much bigger than the width of the pulse, and for the example from the introduction, this means $R$ much bigger than 2.7 mm.

Regarding now the long phonons, the simplest model is as follows. We assume that the rate $\gamma$ is a bounded positive function of the energy, and we set $\Omega f=\gamma(f-P_\gamma f)$, with $P_\gamma$ being the projection on the space $K$ spanned by $1,s_1,\ldots,s_d$, with respect to the scalar product $E[\gamma fg]$. This operator is symmetric and positive, with kernel $K$, and for $\gamma$ constant we obtain the model of Callaway with $\rho=1$. When $\gamma$ goes to 0 at low energies there is no gap, and the functions in the orthogonal of $K$ which depend on the energy only via a factor are multiplied by $\gamma$. We first have:

\begin{proposition}
For a rate $\gamma>0$ depending on the energy, the following happen:
\begin{enumerate}
\item We have the following formula, with the average being over the energies,
$$\frac{m(t)}{t^2}=c(e)^2+(w(e)^2-c(e)^2)E\left[\frac{2(\gamma t-1+e^{-\gamma t})}{(\gamma t)^2}\right]$$
and this function still decreases from $w(e)^2$ to $c(e)^2$.

\item With $\eta=(u-c(e))\chi$, as in Theorem $4.1$, we have
$$D=\lim_{\varepsilon\to0}\left<(\Omega+\varepsilon)^{-1}\eta,\eta\right>=G\cdot E[1/\gamma]$$
with the same $G$ as for a constant rate.

\item If $\gamma$ behaves as $\omega^p$ for $\omega\to0$, then $D$ is finite precisely when $p<d$.
\end{enumerate}
\end{proposition}

\begin{proof}
The energy is independent of the branch and of the direction. So, if $f$ depends only on these, and is orthogonal to $K$, and if $h$ depends only on the energy, then $E[\gamma hfs_a]=E[\gamma h]E[fs_a]=0$, and the same holds with 1 instead of $s_a$. Thus $\Omega(hf)=\gamma hf$.

(1) With $f=u-P_su$ this gives $\left<e^{-r\Omega}u,u\right>=c(e)^2+(w(e)^2-c(e)^2)E[e^{-\gamma r}]$, and the formula follows from Theorem 6.2 (1).

(2) With $f=\eta$ we obtain $\left<(\Omega+\varepsilon)^{-1}\eta,\eta\right>=||\eta||^2E[1/(\gamma+\varepsilon)]$, and $||\eta||^2=G$.

(3) At low energies the energy $\omega$ has a density proportional to $\omega^{d-1}$, because $b(\omega)\to1$ in the definition of $E$, so $E[1/\gamma]$ is finite when $d-1-p>-1$.
\end{proof}

So, the long phonons do not change the limit speed of second sound. However, the formula in (1) shows that the spreading can stay for a long time at an intermediate speed. For instance if a part $a$ of the energy is carried by phonons with a very small rate $\varepsilon$, and the rest by phonons with rate 1, then $m(t)/t^2$ is close to $c(e)^2+a(w(e)^2-c(e)^2)$ for $1<<t<<1/\varepsilon$.

In dimension 3 the theory of Herring \cite{hrr} gives $p=1$ or $p=2$ for the normal collisions, depending on the branch and on the crystal. In terms of the average rate $E[\gamma]$, for $\gamma$ proportional to $\omega^p$ we have
$$E[\gamma]E[1/\gamma]=\frac{I_{4+p}I_{4-p}}{I_4^2}\quad,\quad I_k=\int_0^\infty\frac{x^ke^x}{(e^x-1)^2}\,dx=k!\,\zeta(k)$$
which is 1.33 for $p=1$, and 3.57 for $p=2$. Now since there is no gap, the numbers in Theorem 4.1 are no longer isolated eigenvalues, and for $p=2$ the vector $\eta/\gamma$ is not even in $L^2(X)$. But $D$ is still the damping of second sound, in the following sense:

\begin{theorem}
For a rate $\gamma>0$ depending on the energy, with $E[1/\gamma]<\infty$, we have
$$T\left(q,\frac{t}{q^2}\right)=e^{-Dt}\cos\left(\frac{c(e)t}{q}\right)+o(1)$$
for $q\to0$, uniformly for $t$ in a bounded interval.
\end{theorem}

\begin{proof}
Let $c=c(e)$ and $A_q=(\Omega+iq(u-c))/q^2$, which has positive real part, so that $||e^{-tA_q}||\leq1$.

{\em Step 1.} Let $f_q=(1+A_q)^{-1}\chi$ and $g_q=\Omega^{1/2}f_q/q$. By taking the real part of $\left<(1+A_q)f_q,f_q\right>$ we have $||f_q||^2+||g_q||^2=Re\left<\chi,f_q\right>$, so these vectors are bounded. Let $f,g$ be weak limits of them, for a sequence $q\to0$. Since $\Omega^{1/2}f_q=qg_q\to0$ we have $f\in K$. By projecting the equation $(1+A_q)f_q=\chi$ on $K$ we obtain $P_K(u-c)f=0$, and so $f=a\chi$, by the proof of Theorem 4.1. By multiplying the equation by $q$ we obtain $\Omega^{1/2}g=-i(u-c)f=-ia\eta$, so $g=-ia\Omega^{-1/2}\eta$, with $\Omega^{-1/2}\eta=\gamma^{-1/2}\eta$, which is in $L^2(X)$. Finally, the scalar product of the equation with $\chi$ gives $\left<f_q,\chi\right>+i\left<g_q,\Omega^{-1/2}\eta\right>=1$, and in the limit $a+aD=1$.

{\em Step 2.} We have $||f||^2+||g||^2=a^2(1+D)=a$, which is the limit of $||f_q||^2+||g_q||^2=Re\left<\chi,f_q\right>$. Thus the convergence is strong, and since $a=1/(1+D)$ does not depend on the sequence, we have $f_q\to\chi/(1+D)$. So with $b_q=(1+D)f_q$ we have $b_q\to\chi$ and $A_qb_q=(1+D)(\chi-f_q)\to D\chi$.

{\em Step 3.} The derivative of $e^{-(t-r)A_q}e^{-rD}b_q$ with respect to $r$ is $e^{-(t-r)A_q}e^{-rD}(A_q-D)b_q$, which goes to 0. Thus $e^{-tA_q}\chi\to e^{-tD}\chi$, uniformly on bounded intervals. Now with $\chi_\pm=(1\pm P_su/c)/\sqrt2$ we have $1=(\chi_++\chi_-)/\sqrt2$, and the vector $\chi_+=\chi$ evolves as $e^{-ict/q}e^{-tA_q}\chi$, at time $t/q^2$. The other one is similar, by using $k\to-k$, and we obtain the formula in the statement.
\end{proof}

The next order is more interesting. For $p>d/2$ the average $E[1/\gamma^2]$ is infinite, so the number $\kappa$ from Proposition 8.1 does not exist, and the advance of the pulse is no longer a fixed number of collision times. The precise result is as follows:

\begin{theorem}
Assume that the law of $\gamma$ has density $By^{\nu-1}(1+o(1))$ for $y\to0$, with $1<\nu<2$. When $\gamma$ behaves as a constant times $\omega^p$ for $\omega\to0$, with $d/2<p<d$, this happens with $\nu=d/p$. Consider a plane heater giving the same temperature to all the phonons, with an even and smooth profile, of integral $1$ and with compact support, and assume $w(e)>c=c(e)$. Then the maximum at distance $L$ is reached at a time
$$t_L=\frac{L}{c}-\delta'\left(\frac{L}{c}\right)^{1-\nu/2}+o(L^{1-\nu/2})$$
for $L\to\infty$, with the constant being given by
$$\delta'=-\frac{\sqrt\pi\,B\,\Gamma((\nu+3)/2)}{c\,D^{\nu/2}\cos(\pi(\nu-1)/2)}\,E\left[sgn(u-c)|u-c|^{\nu+1}\chi^2\right]$$
where $D=G\cdot E[1/\gamma]$.
\end{theorem}

\begin{proof}
Let $V=u-c$ and $P=P_K$. We use the operator $A_q$ and the vector $f=f_q$ from the previous proof, with $q>0$, and the letter $C$ for various constants.

{\em Step 1.} We compute $f$ for $q\to0$. Let $b=P_\gamma f$, $a=q^2+iqV$, and let $F(a)=E[1/(\gamma+a)]$, with the average being over the energies. The equation for $f$ is $(\gamma+a)f=\gamma b+q^2\chi$, and by inserting this in $P(\gamma(f-b))=0$ we obtain
$$\left(P+\frac{iPVP}{q}-P(iV+q)^2F(a)P\right)b=P(1-aF(a))\chi$$

Since $b$ is bounded, and $PVP$ has kernel $\mathbb C\chi$ on $K$, we have $b=\beta\chi+O(q)$, with $\beta=\left<b,\chi\right>$. The scalar product with $\chi$ gives then $1/\beta-1=E[V^2F(iqV)\chi^2]+O(q)$. Now from the assumption on $\gamma$ we obtain, for $a\to0$ with $Re(a)\geq0$,
$$F(a)=E[1/\gamma]-\frac{\pi B}{\sin(\pi(\nu-1))}\,a^{\nu-1}+o(|a|^{\nu-1})$$
because $F(0)-F(a)$ is the average of $a/(\gamma(\gamma+a))$, and $\int_0^\infty y^{\nu-2}/(1+y)dy=\pi/\sin(\pi(\nu-1))$. We conclude that $1/\beta=1+d(q)$, with
$$d(q)=D-zq^{\nu-1}+o(q^{\nu-1})\quad,\quad z=\frac{\pi B}{\sin(\pi(\nu-1))}\,E[V^2(iV)^{\nu-1}\chi^2]$$

{\em Step 2.} We have $f-b=(q^2\chi-ab)/(\gamma+a)$, which is bounded by a constant times $\min(1,q/\gamma)$, so $||f-b||=O(q^{\nu/2})$. Thus $h=(1+d(q))f$ satisfies $h-\chi=O(q^{\nu/2})$, and $(A_q-d(q))h=(1+d(q))(\chi-h)$. As in Step 3 of the previous proof, and since $Re(d(q))\geq D/2$, we obtain $e^{-tA_q}\chi=e^{-td(q)}\chi+O(q^{\nu/2})$, uniformly over $t\geq0$. So, for $q$ small, and uniformly in $t$,
$$T(q,t)=Re(M)+O(q^{\nu/2})\quad,\quad\frac{\partial T(q,t)}{\partial t}=cq\,Im(M)+O(q^{1+\nu/2})\quad,\quad M=e^{-icqt-d(q)q^2t}$$
by using $\partial T/\partial t=-iq\left<e^{-t(\Omega+iqu)}1,u\right>$ for the second formula.

{\em Step 3.} We need as well a bound for all $q>0$. Let $b_0(t)=E[\gamma e^{-\gamma t}]$ and $k(t)=E[\gamma^2e^{-\gamma t}]/E[\gamma]$, which are probability densities, and $h_q(t)=k(t)||Pe^{-iqut}P||$. By writing the solution in terms of $P(\gamma e^{-t(\Omega+iqu)}1)$, which satisfies a convolution equation on $K$, we obtain
$$|T(q,t)|+\frac{1}{q}\left|\frac{\partial T(q,t)}{\partial t}\right|\leq C\,E[e^{-\gamma t}]+C\sum_{n\geq0}(b_0*h_q^{*n}*b_0)(t)$$

We have $\int h_q\leq1-\delta\min(q^2,1)$ for some $\delta>0$. Indeed, $(1-P)u$ is injective on $K$, because $u$ has no atoms, and $w>c$, so $||Pe^{-ixu}P||\leq1-\delta x^2$ for $x$ small, and this gives the bound for $q$ small, and a loss for any $q$. For $q\to\infty$ the integral goes to 0, because the law of $u$ has no atoms. Let us cut now the sum at $n=\varepsilon t$. The terms with $n\geq\varepsilon t$ contribute with $O(e^{-\varepsilon\delta t\min(q^2,1)})$. For the other ones we replace $h_q$ by $k$, and we obtain the probability density for having a sum of at most $\varepsilon t+2$ independent times equal to $t$. We have $b_0(t)=O(t^{-1-\nu})$ and $k(t)=O(t^{-2-\nu})$. If one of the times is bigger than $1/\lambda$, with $\lambda=N\log(t)/t$, this gives $O(t\lambda^{1+\nu}+t^2\lambda^{2+\nu})$, and if not, by multiplying the densities by $e^{\lambda s}$, whose integrals become at most $1+C\lambda$, we obtain $O(te^{-\lambda t}(1+C\lambda)^{\varepsilon t+2})$, which is $O(t^{-3})$ for $\varepsilon$ small and $N$ large. We conclude that
$$|T(q,t)|+\frac{1}{q}\left|\frac{\partial T(q,t)}{\partial t}\right|\leq C\left(e^{-\varepsilon\delta t\min(q^2,1)}+t^{-\nu}(\log t)^{2+\nu}\right)$$

{\em Step 4.} We go back to the pulse. By Step 3 the numbers $q>(N\log(t)/t)^{1/2}$ contribute with $o(t^{-(\nu+1)/2})$ to the temperature and to its derivative, because $\nu>1$. For the other ones we use Step 2, with $q=y/\sqrt{t}$, and the error for the derivative is $O((\log(t)/t)^{1+\nu/4})$, which is small too, because $\nu<2$. The temperature is then the one from Theorem 7.2, with $G/\gamma$ replaced by $D$, up to $o(t^{-1/2})$, so at the maximum we have $L-ct=Y\sqrt{t}$ with $Y\to0$. For the derivative we obtain, with $J_n=\int_0^\infty y^ne^{-Dy^2}dy$,
$$\frac{2\pi t}{c}\cdot\frac{\partial T}{\partial t}(L,t)=J_2Y+O(Y^3)+t^{-(\nu-1)/2}\left(J_{\nu+2}\,Im(z)+o(1)\right)$$
and since this vanishes, $t_L=L/c+(Im(z)/c)(J_{\nu+2}/J_2)(L/c)^{1-\nu/2}$, up to smaller terms. Now $J_{\nu+2}/J_2=2D^{-\nu/2}\Gamma((\nu+3)/2)/\sqrt\pi$, and $Im((iV)^{\nu-1})=sgn(V)|V|^{\nu-1}\sin(\pi(\nu-1)/2)$, which gives the constant in the statement.
\end{proof}

In dimension 3, for $p=2$, the advance grows as $L^{1/4}$. For bismuth, with $\gamma$ proportional to $\omega^2$, and with the times in units of $1/E[\gamma]$, we obtain $\delta'=1.33$ along the trigonal axis, and $\delta'=0.97$ along the binary axis. In both cases this is positive, so the pulse is in advance, as before. The program {\tt gapless.py} computes the full solution along the trigonal axis, for a heater which is a black body, and finds for $L/c=100,400,1600$ the advances 3.85, 5.78 and 8.35, while $\delta'(L/c)^{1/4}$ is 4.20, 5.94 and 8.40. We have checked as well with {\tt longwaves.py} the first correction to the speed of the waves, which comes from $z$, and is of order $q^{\nu}$ instead of $q^2$.

In practice, for these power laws, the effects are small. For a plane heater, and for 3.86 mm of bismuth along the trigonal axis, with $E[\gamma]$ being 3 collisions per $\mu$s, the program {\tt rates.py} finds the arrival times 5.61, 5.55 and 5.45 $\mu$s, for $p=0,1,2$. However, the average rate is not always the good quantity. For instance if $99\%$ of the energy is carried by phonons with rate 0.6, and the other ones collide so often that the average is still 3, then the arrival time is 4.67 $\mu$s, because the phonons of the second type almost do not contribute.

\section{The waves with several speeds}

We go back now to the case where a part $1-\rho>0$ of the collisions destroy the momentum. In this case there are no waves at very long wavelengths, because the modes close to 0 are $-\alpha q^2$, given by the diffusion, and $-(1-\rho)\gamma$, for the momentum. We use the following notion, from \cite{top}:

\begin{definition}
We say that there are waves, for a given $q>0$, when there is a mode which is not real, with $Re(s)>-\gamma$, seen by the temperature.
\end{definition}

Here the last condition means that we only look at the functions which are invariant under the symmetries fixing $e$. In the isotropic case the corresponding part of $K$ is spanned by $1$ and by $s_e=s\cdot e$, and with $p=s+\gamma$ the modes are given by $D(p)=0$, where
$$D(p)=\det\begin{pmatrix}1-\gamma E\left[\frac{1}{p+iqu}\right]&-\rho\gamma E\left[\frac{s_e}{p+iqu}\right]\frac{1}{E[s_e^2]}\\-\gamma E\left[\frac{s_e}{p+iqu}\right]&1-\rho\gamma E\left[\frac{s_e^2}{p+iqu}\right]\frac{1}{E[s_e^2]}\end{pmatrix}$$
with $Re(p)>0$. For one speed of sound the exact range of $\rho$ where there are waves was found in \cite{top}. For gases, where the sound waves disappear at a critical wave number, similar results were proved by Kogelbauer and Karlin \cite{kka}. For several speeds, we have the following result:

\begin{theorem}
Consider an isotropic crystal in dimension $d\geq2$, with speeds of sound $c_1,\ldots,c_N$, in the model of Callaway with $\rho<1$. With $S_k=\sum_jc_j^{-k}$, there are waves, for some $q>0$, when
$$\rho>\frac{m^2}{4d}\cdot\frac{S_{d+1}^2}{S_dS_{d+2}}\quad,\quad m=\frac{\sqrt\pi\,\Gamma(d/2)}{\Gamma((d-1)/2)}$$
and in particular when $\rho>m^2/(4d)$, for any speeds. In dimension $3$ this number is $\pi^2/48$.
\end{theorem}

\begin{proof}
For $p>0$ the number $D(p)$ is real, because $u,s_e$ are odd, and $D(p)\to1$ for $p\to\infty$.

{\em Step 1.} We compute $D(0)$, as a limit from the right. For the branch $j$ we have $u=c_jz$ and $s_e=z/c_j$, where $z$ is the first coordinate of a random point of the unit sphere, whose density at 0 is $m/\pi$. Thus we have, in the limit $p\to0$:
$$E\left[\frac{1}{p+iqu}\right]\to\frac{m}{q}\cdot\frac{S_{d+1}}{S_d}\quad,\quad E\left[\frac{s_e}{p+iqu}\right]\to\frac{S_{d+2}}{iqS_d}\quad,\quad E\left[\frac{s_e^2}{p+iqu}\right]\to0$$
and we have as well $E[s_e^2]=S_{d+2}/(dS_d)$. So, with $g=\gamma/q$, we obtain
$$D(0)=1-mg\frac{S_{d+1}}{S_d}+d\rho g^2\frac{S_{d+2}}{S_d}$$
and when $\rho$ is as in the statement, the discriminant is negative, so $D(0)>0$ for any $g>0$.

{\em Step 2.} For $q$ small there are 2 zeros with $Re(p)>0$, close to $\gamma$ and $\rho\gamma$, which are different, since $\rho<1$, and so they are real. For $q$ large the averages in the above matrix are $O(\gamma/q)$, uniformly over $p>0$, because the density of $z$ is bounded near 0, and so there are no real zeros. All the real zeros are in $(0,\gamma]$, and by Step 1 they stay away from 0 when $q$ stays in a compact set. So, there is a biggest $q$ having a real zero $p>0$. In a small disk around $p$, contained in $Re(p)>0$, the number of zeros does not change for the slightly bigger values of $q$, and these zeros cannot be real. Thus we have found a mode which is not real.

{\em Step 3.} This mode is seen by the temperature. Indeed, the transform of the temperature is, up to a constant, the lower diagonal entry divided by $D(p)$. If this entry was 0 at our zero, then the product of the 2 other entries would be 0, so $E[s_e/(p+iqu)]=0$. But this number is $-iqE[z^2/(p^2+q^2u^2)]$, which is not 0 for $Re(p)>0$, because for $p$ not real the imaginary part of $1/(p^2+q^2u^2)$ has constant sign.

{\em Step 4.} For the last assertions, we have $S_{d+1}^2\leq S_dS_{d+2}$ by Cauchy-Schwarz, and in dimension 3 we have $m=\pi/2$.
\end{proof}

When there are not too many branches, we can do better. In dimension $d$ an isotropic solid has $d$ branches, one longitudinal and $d-1$ transverse, and for this number of branches the exact threshold for one speed, found in \cite{top}, is always enough:

\begin{theorem}
Consider an isotropic crystal in dimension $d\geq2$, with at most $d$ branches, in the model of Callaway with $\rho<1$. With $m$ as before, there are waves, for some $q>0$, when
$$\rho>\rho_0\quad,\quad\rho_0=\frac{z_0(m-z_0)}{d}\quad,\quad z_0=m-\sqrt{m^2-d+2}$$
and for $d\geq3$, when the speeds are not all equal, there are waves as well for $\rho$ slightly smaller than $\rho_0$. This number is $\rho_0=0.1451\ldots$ in dimension $3$, and $\rho_0=0$ in dimension $2$.
\end{theorem}

\begin{proof}
Let $X=1/c_j$, with probabilities proportional to $c_j^{-d}$, and with the unit of speed chosen such that $E[X]=1$. Let $b,h,k$ be the averages of $X^2,X^3,X^4$, and let $r=d\rho$.

{\em Step 1.} With $a=p/q$ and $g=\gamma/q$, and with $I(t)=E[1/(t+iz)]$ and $J(t)=1-tI(t)$, by averaging first over $z$ and $-z$ the determinant becomes
$$D(a,g)=\left(1-gE[XI(aX)]\right)\left(1-\frac{rga}{b}E[X^4J(aX)]\right)+\frac{rg^2}{b}E[X^2J(aX)]^2$$

We have $I(0)=m$ and $I'(0)=-(d-2)$, as limits from the right, the second one being obtained by integrating by parts. Thus $D(0,g)=1-mg+rbg^2$. If this is strictly positive for any $g$, we are done, by the proof of Theorem 10.2. If not, let $g_0$ be its smallest zero, and set $y=rg_0$. By using $1-mg_0=-rbg_0^2$, the derivative with respect to $a$ at this point is
$$\frac{\partial D}{\partial a}(0,g_0)=g_0H(y)\quad,\quad H(y)=(d-2)b-2mhy+ky^2$$

{\em Step 2.} If $H(y)<0$ there are waves. Indeed, we have then $D(a,g_0)<0$ for $a>0$ small, and so $D(a,g)<0$ for $g$ slightly smaller than $g_0$ too. Since $D\to1$ for $a\to\infty$, for these $g$ there is a real zero $a>0$. On the other hand there are no real zeros for $g$ small, and for $g<g_0$ we have $D(0,g)>0$. So there is a smallest $g$ having a real zero $a>0$, and for the slightly smaller values of $g$ there are zeros which are not real, as in the proof of Theorem 10.2, and which are seen by the temperature.

{\em Step 3.} We show that $X\leq2$. If $X_{max}$ is the biggest value, and $t_j=X_j/X_{max}$, then from $E[X]=1$ we obtain, with one of the $t_j$ being 1, and with $N\leq d$ branches,
$$X_{max}=\frac{\sum_jt_j^d}{\sum_jt_j^{d+1}}\leq1+\sum_jt_j^d(1-t_j)\leq1+(d-1)\frac{d^d}{(d+1)^{d+1}}<2$$

Thus $k\leq2h$. We have $b\geq1$ and $y\leq m/(2b)$, and so $H$ is decreasing up to $y$.

{\em Step 4.} For $d=2$ we have $H(0)=0$, so $H(y)<0$. For $d\geq3$ we have $m^2>\pi(d-2)/2$, because $\log\Gamma$ is convex, and this gives $0<z_0<m/2$. Assume $r\geq d\rho_0=z_0(m-z_0)$. From $r=y(m-by)\leq y(m-y)$ and $y\leq m/2$ we obtain $y\geq z_0$. So $H(y)\leq H(z_0)$, and by using $d-2=2mz_0-z_0^2$ we have
$$H(z_0)=z_0\left(z_0(k-b)-2m(h-b)\right)$$

Now since $E[X]=1$ we have $h-b=E[(X-1)^2(X+1)]$ and $k-b=E[(X-1)^2(X^2+2X+2)]$, and the quotient of $X^2+2X+2$ by $X+1$ is at most $10/3$ for $X\leq2$. Thus $k-b\leq\frac{10}{3}(h-b)$, and since $z_0<m/2$ we obtain $H(z_0)\leq0$, with equality only when all the speeds are equal. If they are not all equal, $H(y)<0$ for $\rho\geq\rho_0$, and by continuity also for $\rho$ slightly smaller. If they are equal, $H(z_0)=0$, and for $\rho>\rho_0$ we have $y>z_0$, and so $H(y)<0$.
\end{proof}

The number $z_0$ has dimension 3 value $\pi/2-\sqrt{\pi^2/4-1}$. The proof gives more, because for given speeds we can look for the smallest $\rho$ where $H(y)<0$, which is the solution of $D=\partial D/\partial a=0$ at $a=0$. Here are the results in dimension 3, for the speeds $1,1,r$, compared with the bound in Theorem 10.2:
\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
$r$&1&1.2&1.5&1.7&2&3\\
\hline
waves above&0.1451&0.1440&0.1423&0.1421&0.1423&0.1437\\
\hline
Theorem 10.2&0.2056&0.2046&0.2028&0.2025&0.2026&0.2040\\
\hline
\end{tabular}
\end{center}

Thus there are waves for any $\rho$ bigger than the numbers in the first line, and these almost do not depend on the speeds. The program {\tt waves.py}, which counts the zeros of $D$ numerically, finds none for $\rho$ slightly smaller. The case $r=1.7$ is the one studied in \cite{bbe}, as a model for sodium fluoride, where the critical damping is computed for 9 values of $\rho$, from 1 to 0.19. By solving $D=0$ on the boundary $Re(p)=0$, our program finds the same critical values of $\gamma/q$, and the same speeds of the waves there, up to $1\%$, and for smaller $\rho$ the speed of the waves goes to 0 at the above numbers.

The argument in the proof of Theorem 10.2 works as well for an anisotropic crystal, in the direction of an axis of symmetry, and only the formula of $D(0)$ changes. For bismuth, along the trigonal axis, the program {\tt axes.py} estimates the corresponding averages, and finds waves for $\rho$ bigger than about 0.23. Along the binary axis this method is not good enough, because of the many phonons having $u$ close to 0, and it only gives waves for $\rho$ bigger than about 0.97. We have the following question:

\begin{question}
For an isotropic crystal in dimension $3$, with $3$ branches, are there no waves below the numbers in the above table? What happens for the anisotropic crystals?
\end{question}

The assumption on the number of branches is important here. For instance in dimension 3, with $8^6$ branches of speed 1, and one of speed $1/8$, we have $4bk>\pi^2h^2$, so $H$ is strictly positive, and the above mechanism does not work, although there are waves by Theorem 10.2. For the anisotropic crystals, we do not even know if there is a threshold, or if the waves can exist for some values of $\rho$ and disappear for some bigger ones.

\section{Heat pulses in bismuth}

We compute now the heat pulses in bismuth, in the model of Callaway, for the 2 crystals in section 1, having 3.86 mm along the trigonal axis, and 9.06 mm along the binary axis. The curves in our pictures are computed by {\tt pictures.py}. By symmetry, along these axes the momentum orthogonal to the axis is not seen by the temperature, for a plane heater.

We start with the plane heater, covering the whole face. The program {\tt pulses.py} inverts numerically the exact solution in Fourier-Laplace coordinates, with the law of $(u,s_e)$ coming from the elastic constants. Explicitly, let $\xi$ be as in section 8, and let $A_k,B_k$ be the averages of $\xi^k$ and of $\xi^kf_0$, divided by $p+\gamma+iqu$. Then the transform of the temperature is
$$\frac{(1-\rho\gamma A_2)B_0+\rho\gamma A_1B_1}{(1-\gamma A_0)(1-\rho\gamma A_2)-\rho\gamma^2A_1^2}$$
with $p$ being the Laplace variable. The heater emits as a black body, so that each phonon is emitted with probability proportional to $|u|$. The duration of the pulse is modeled by a Gaussian with standard deviation $\tau=0.3$ $\mu$s, and the time is counted from its center. There is also a smoothing of 0.04 mm in space. What we compute is the temperature at distance $L$ in an infinite crystal, which is the direct pulse, and the echoes coming from the 2 faces are not included. Here is this temperature, along the trigonal axis, when all the collisions conserve the momentum:

\begin{center}
\begin{tikzpicture}[xscale=1.45,yscale=3.6]
\draw[->] (1.5,0)--(9.2,0) node[right]{\small $\mu$s};
\foreach \x in {2,3,4,5,6,7,8,9} \draw (\x,.02)--(\x,-.02) node[below]{\small \x};
\draw[dashed] (6.162,0)--(6.162,1.12) node[above]{\small $L/c$};
\draw[brown,thick] plot coordinates {(1.512,0.008)(1.570,0.011)(1.629,0.015)(1.688,0.020)(1.746,0.025)(1.805,0.031)(1.863,0.038)(1.922,0.044)(1.980,0.051)(2.039,0.057)(2.098,0.063)(2.156,0.069)(2.215,0.074)(2.273,0.081)(2.332,0.088)(2.391,0.097)(2.449,0.109)(2.508,0.125)(2.566,0.146)(2.625,0.172)(2.684,0.205)(2.742,0.244)(2.801,0.289)(2.859,0.340)(2.918,0.396)(2.977,0.455)(3.035,0.515)(3.094,0.575)(3.152,0.632)(3.211,0.685)(3.270,0.734)(3.328,0.777)(3.387,0.814)(3.445,0.846)(3.504,0.872)(3.562,0.895)(3.621,0.913)(3.680,0.929)(3.738,0.942)(3.797,0.953)(3.855,0.963)(3.914,0.971)(3.973,0.979)(4.031,0.985)(4.090,0.991)(4.148,0.995)(4.207,0.998)(4.266,1.000)(4.324,1.000)(4.383,0.999)(4.441,0.997)(4.500,0.994)(4.559,0.990)(4.617,0.985)(4.676,0.979)(4.734,0.972)(4.793,0.965)(4.852,0.957)(4.910,0.949)(4.969,0.940)(5.027,0.931)(5.086,0.921)(5.145,0.911)(5.203,0.900)(5.262,0.888)(5.320,0.876)(5.379,0.864)(5.438,0.850)(5.496,0.837)(5.555,0.823)(5.613,0.810)(5.672,0.796)(5.730,0.782)(5.789,0.769)(5.848,0.755)(5.906,0.743)(5.965,0.730)(6.023,0.718)(6.082,0.705)(6.141,0.694)(6.199,0.682)(6.258,0.671)(6.316,0.660)(6.375,0.649)(6.434,0.638)(6.492,0.628)(6.551,0.618)(6.609,0.608)(6.668,0.598)(6.727,0.588)(6.785,0.579)(6.844,0.570)(6.902,0.561)(6.961,0.552)(7.020,0.543)(7.078,0.534)(7.137,0.526)(7.195,0.518)(7.254,0.509)(7.312,0.501)(7.371,0.494)(7.430,0.486)(7.488,0.478)(7.547,0.471)(7.605,0.463)(7.664,0.456)(7.723,0.449)(7.781,0.442)(7.840,0.435)(7.898,0.428)(7.957,0.422)(8.016,0.416)(8.074,0.409)(8.133,0.403)(8.191,0.397)(8.250,0.392)(8.309,0.386)(8.367,0.380)(8.426,0.375)(8.484,0.370)(8.543,0.364)(8.602,0.359)(8.660,0.354)(8.719,0.349)(8.777,0.344)(8.836,0.339)(8.895,0.334)(8.953,0.329)};
\draw[blue,thick] plot coordinates {(1.512,0.002)(1.570,0.003)(1.629,0.004)(1.688,0.005)(1.746,0.007)(1.805,0.009)(1.863,0.011)(1.922,0.013)(1.980,0.015)(2.039,0.018)(2.098,0.020)(2.156,0.023)(2.215,0.025)(2.273,0.028)(2.332,0.032)(2.391,0.035)(2.449,0.040)(2.508,0.046)(2.566,0.053)(2.625,0.061)(2.684,0.072)(2.742,0.085)(2.801,0.100)(2.859,0.118)(2.918,0.139)(2.977,0.163)(3.035,0.189)(3.094,0.217)(3.152,0.248)(3.211,0.281)(3.270,0.315)(3.328,0.350)(3.387,0.386)(3.445,0.423)(3.504,0.460)(3.562,0.496)(3.621,0.533)(3.680,0.569)(3.738,0.605)(3.797,0.639)(3.855,0.673)(3.914,0.705)(3.973,0.737)(4.031,0.766)(4.090,0.795)(4.148,0.821)(4.207,0.846)(4.266,0.869)(4.324,0.890)(4.383,0.909)(4.441,0.926)(4.500,0.942)(4.559,0.955)(4.617,0.967)(4.676,0.976)(4.734,0.984)(4.793,0.991)(4.852,0.995)(4.910,0.998)(4.969,1.000)(5.027,1.000)(5.086,0.999)(5.145,0.996)(5.203,0.992)(5.262,0.988)(5.320,0.982)(5.379,0.975)(5.438,0.967)(5.496,0.959)(5.555,0.950)(5.613,0.940)(5.672,0.930)(5.730,0.919)(5.789,0.907)(5.848,0.896)(5.906,0.884)(5.965,0.871)(6.023,0.859)(6.082,0.846)(6.141,0.833)(6.199,0.820)(6.258,0.807)(6.316,0.794)(6.375,0.781)(6.434,0.768)(6.492,0.755)(6.551,0.742)(6.609,0.729)(6.668,0.716)(6.727,0.703)(6.785,0.690)(6.844,0.678)(6.902,0.665)(6.961,0.653)(7.020,0.641)(7.078,0.629)(7.137,0.617)(7.195,0.606)(7.254,0.594)(7.312,0.583)(7.371,0.572)(7.430,0.561)(7.488,0.550)(7.547,0.540)(7.605,0.530)(7.664,0.520)(7.723,0.510)(7.781,0.500)(7.840,0.490)(7.898,0.481)(7.957,0.472)(8.016,0.463)(8.074,0.454)(8.133,0.446)(8.191,0.437)(8.250,0.429)(8.309,0.421)(8.367,0.413)(8.426,0.405)(8.484,0.398)(8.543,0.390)(8.602,0.383)(8.660,0.376)(8.719,0.369)(8.777,0.362)(8.836,0.355)(8.895,0.349)(8.953,0.342)};
\draw[blue,thick] plot coordinates {(1.512,0.000)(1.570,0.000)(1.629,0.000)(1.688,0.000)(1.746,0.000)(1.805,0.000)(1.863,0.000)(1.922,0.000)(1.980,0.001)(2.039,0.001)(2.098,0.001)(2.156,0.001)(2.215,0.001)(2.273,0.002)(2.332,0.002)(2.391,0.002)(2.449,0.003)(2.508,0.003)(2.566,0.004)(2.625,0.005)(2.684,0.006)(2.742,0.008)(2.801,0.009)(2.859,0.011)(2.918,0.014)(2.977,0.017)(3.035,0.021)(3.094,0.025)(3.152,0.031)(3.211,0.037)(3.270,0.045)(3.328,0.055)(3.387,0.065)(3.445,0.078)(3.504,0.092)(3.562,0.108)(3.621,0.126)(3.680,0.147)(3.738,0.169)(3.797,0.194)(3.855,0.220)(3.914,0.248)(3.973,0.279)(4.031,0.311)(4.090,0.344)(4.148,0.379)(4.207,0.415)(4.266,0.452)(4.324,0.490)(4.383,0.527)(4.441,0.565)(4.500,0.602)(4.559,0.639)(4.617,0.675)(4.676,0.710)(4.734,0.743)(4.793,0.775)(4.852,0.805)(4.910,0.833)(4.969,0.860)(5.027,0.884)(5.086,0.906)(5.145,0.925)(5.203,0.943)(5.262,0.958)(5.320,0.970)(5.379,0.980)(5.438,0.989)(5.496,0.994)(5.555,0.998)(5.613,1.000)(5.672,1.000)(5.730,0.998)(5.789,0.994)(5.848,0.988)(5.906,0.981)(5.965,0.973)(6.023,0.963)(6.082,0.952)(6.141,0.940)(6.199,0.927)(6.258,0.913)(6.316,0.899)(6.375,0.883)(6.434,0.867)(6.492,0.851)(6.551,0.834)(6.609,0.817)(6.668,0.799)(6.727,0.782)(6.785,0.764)(6.844,0.746)(6.902,0.728)(6.961,0.709)(7.020,0.691)(7.078,0.673)(7.137,0.656)(7.195,0.638)(7.254,0.620)(7.312,0.603)(7.371,0.586)(7.430,0.569)(7.488,0.552)(7.547,0.536)(7.605,0.520)(7.664,0.504)(7.723,0.488)(7.781,0.473)(7.840,0.459)(7.898,0.444)(7.957,0.430)(8.016,0.416)(8.074,0.403)(8.133,0.389)(8.191,0.377)(8.250,0.364)(8.309,0.352)(8.367,0.340)(8.426,0.329)(8.484,0.318)(8.543,0.307)(8.602,0.296)(8.660,0.286)(8.719,0.276)(8.777,0.266)(8.836,0.257)(8.895,0.248)(8.953,0.239)};
\draw[magenta,very thick] plot coordinates {(1.512,0.000)(1.570,0.000)(1.629,0.000)(1.688,0.000)(1.746,0.000)(1.805,0.000)(1.863,0.000)(1.922,0.000)(1.980,0.000)(2.039,0.000)(2.098,0.000)(2.156,0.000)(2.215,0.000)(2.273,0.000)(2.332,0.000)(2.391,0.000)(2.449,0.000)(2.508,0.000)(2.566,0.000)(2.625,0.000)(2.684,0.000)(2.742,0.000)(2.801,0.000)(2.859,0.000)(2.918,0.000)(2.977,0.000)(3.035,0.000)(3.094,0.000)(3.152,0.000)(3.211,0.000)(3.270,0.000)(3.328,0.001)(3.387,0.001)(3.445,0.001)(3.504,0.002)(3.562,0.002)(3.621,0.003)(3.680,0.005)(3.738,0.006)(3.797,0.008)(3.855,0.011)(3.914,0.015)(3.973,0.020)(4.031,0.026)(4.090,0.033)(4.148,0.042)(4.207,0.053)(4.266,0.066)(4.324,0.081)(4.383,0.099)(4.441,0.119)(4.500,0.143)(4.559,0.169)(4.617,0.199)(4.676,0.231)(4.734,0.267)(4.793,0.305)(4.852,0.345)(4.910,0.388)(4.969,0.433)(5.027,0.479)(5.086,0.526)(5.145,0.574)(5.203,0.621)(5.262,0.667)(5.320,0.713)(5.379,0.756)(5.438,0.797)(5.496,0.835)(5.555,0.870)(5.613,0.901)(5.672,0.928)(5.730,0.951)(5.789,0.970)(5.848,0.984)(5.906,0.994)(5.965,0.999)(6.023,1.000)(6.082,0.997)(6.141,0.989)(6.199,0.978)(6.258,0.964)(6.316,0.946)(6.375,0.925)(6.434,0.902)(6.492,0.876)(6.551,0.849)(6.609,0.820)(6.668,0.790)(6.727,0.758)(6.785,0.726)(6.844,0.694)(6.902,0.661)(6.961,0.629)(7.020,0.596)(7.078,0.564)(7.137,0.533)(7.195,0.502)(7.254,0.473)(7.312,0.444)(7.371,0.416)(7.430,0.389)(7.488,0.363)(7.547,0.339)(7.605,0.315)(7.664,0.293)(7.723,0.272)(7.781,0.252)(7.840,0.233)(7.898,0.216)(7.957,0.199)(8.016,0.183)(8.074,0.169)(8.133,0.155)(8.191,0.143)(8.250,0.131)(8.309,0.120)(8.367,0.110)(8.426,0.101)(8.484,0.092)(8.543,0.084)(8.602,0.077)(8.660,0.070)(8.719,0.064)(8.777,0.058)(8.836,0.053)(8.895,0.048)(8.953,0.043)};
\node[brown] at (3.35,.9){\small 0.3};
\node[magenta] at (7.25,.8){\small 10};
\end{tikzpicture}

\smallskip

{\footnotesize Heat pulses in bismuth, 3.86 mm along the trigonal axis, each one divided by its maximum. The rates $\gamma$ are 0.3, 1, 3 and 10 collisions per $\mu$s, from left to right.}
\end{center}

When the rate increases, the maximum moves from the arrival of the transverse phonons towards $L/c$, and the pulse becomes narrow again. The arrival times of the maximum are as follows, in $\mu$s, with the limits being $L/c$:
\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|c|}
\hline
$\gamma$ ($\mu$s$^{-1}$)&0.3&1&3&8&20&40&limit\\
\hline
trigonal, 3.86 mm&4.32&5.00&5.64&5.96&6.10&6.14&6.16\\
\hline
binary, 9.06 mm&10.69&12.07&13.20&13.57&13.71&13.76&13.79\\
\hline
\end{tabular}
\end{center}

Thus the maximum is always in advance with respect to second sound, in agreement with Theorem 8.2, and it gets to within $3\%$ of the limit when the phonons collide about 50 times on the way. If only $95\%$ of the collisions conserve the momentum, then the arrival times along the trigonal axis become 5.69 and 6.22, for the total rates 3 and 10.

These arrival times depend also on the heater. If we give the same temperature to all the phonons on the surface, instead of using a black body, then the limits are the same, but for small rates the times are different, and for instance for $\gamma=1$ we obtain 5.35 instead of 5.00. So, it is not possible to find the rate of the collisions from the arrival times, without knowing well how the heat enters.

We discuss now the small heaters. We assume that the heater and the thermometer are disks of the same radius $R$, facing each other, in an infinite crystal. Let $\gamma_N,\gamma_R$ be the rates of the collisions which conserve and which destroy the momentum, so that in our usual notations $\gamma=\gamma_N+\gamma_R$ and $\rho=\gamma_N/\gamma$. We normalize the slowness, by a linear change of coordinates, such that $h=(1,s_1,s_2,s_3)$ is an orthonormal basis of $K$. Then the transforms $y_a$ of the averages $E[h_af]$ are found by solving the following $4\times4$ linear system, with $f_0=|u|/E[|u|]$, and with $\gamma_1=\gamma$, and $\gamma_a=\gamma_N$ for $a=2,3,4$:
$$y_a=E\left[\frac{h_af_0}{p+\gamma+iq\cdot v}\right]+\sum_{b=1}^4\gamma_bE\left[\frac{h_ah_b}{p+\gamma+iq\cdot v}\right]y_b$$

The heater and the thermometer multiply each wave vector by $(2J_1(kR)/(kR))^2$, with $k$ being the length of the component of $q$ orthogonal to the axis, and with $J_1$ being the Bessel function. The pulse is now a Gaussian in time with $\tau=0.2$ $\mu$s, and we use a smoothing in space, which is 0.10 mm for the trigonal axis, and 0.11 mm for the binary one. The rest is a numerical inversion, done by the programs {\tt disks.py}, when $\gamma_R=0$, and {\tt losses.py}, in general. For a point heater, and one speed of sound, such solutions appear in \cite{qia}. By the arrival time we mean the first local maximum after 3 $\mu$s, and we have checked with finer grids that our times are correct up to about 0.01 $\mu$s. Here are the arrival times along the trigonal axis, for 3.86 mm, with $\gamma_R=0$:
\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
$\gamma$ ($\mu$s$^{-1}$)&0.05&1.2&3&7&20&limit\\
\hline
$R=0.5$ mm&3.72&3.89&4.53&5.07&5.50&6.16\\
\hline
$R=1$ mm&3.70&4.01&4.65&5.17&5.61&6.16\\
\hline
$R=2$ mm&3.58&4.30&4.94&5.44&5.82&6.16\\
\hline
plane&3.39&5.09&5.62&5.92&6.08&6.16\\
\hline
\end{tabular}
\end{center}

Thus the finite size changes the arrival time by about 1 $\mu$s, when there are a few collisions per $\mu$s. Here are the pulses for $\gamma=3$, where we can see how the slow part of the pulse, coming from the phonons flying obliquely, disappears for a small heater:

\begin{center}
\begin{tikzpicture}[xscale=1.45,yscale=3]
\draw[->] (2,0)--(9.2,0) node[right]{\small $\mu$s};
\foreach \x in {3,4,5,6,7,8,9} \draw (\x,.02)--(\x,-.02) node[below]{\small \x};
\draw[dashed] (6.162,0)--(6.162,1.12) node[above]{\small $L/c$};
\draw[blue,thick] plot coordinates {(2.016,0.001)(2.086,0.001)(2.156,0.001)(2.227,0.001)(2.297,0.001)(2.367,0.002)(2.438,0.002)(2.508,0.003)(2.578,0.003)(2.648,0.004)(2.719,0.005)(2.789,0.007)(2.859,0.009)(2.930,0.011)(3.000,0.014)(3.070,0.018)(3.141,0.024)(3.211,0.030)(3.281,0.039)(3.352,0.050)(3.422,0.063)(3.492,0.078)(3.562,0.097)(3.633,0.118)(3.703,0.143)(3.773,0.172)(3.844,0.203)(3.914,0.238)(3.984,0.275)(4.055,0.316)(4.125,0.358)(4.195,0.403)(4.266,0.448)(4.336,0.495)(4.406,0.541)(4.477,0.588)(4.547,0.633)(4.617,0.678)(4.688,0.720)(4.758,0.760)(4.828,0.798)(4.898,0.833)(4.969,0.865)(5.039,0.894)(5.109,0.919)(5.180,0.940)(5.250,0.959)(5.320,0.973)(5.391,0.985)(5.461,0.993)(5.531,0.998)(5.602,1.000)(5.672,0.999)(5.742,0.996)(5.812,0.990)(5.883,0.981)(5.953,0.971)(6.023,0.959)(6.094,0.945)(6.164,0.930)(6.234,0.913)(6.305,0.896)(6.375,0.877)(6.445,0.858)(6.516,0.837)(6.586,0.817)(6.656,0.796)(6.727,0.774)(6.797,0.753)(6.867,0.731)(6.938,0.709)(7.008,0.688)(7.078,0.666)(7.148,0.645)(7.219,0.624)(7.289,0.603)(7.359,0.582)(7.430,0.562)(7.500,0.542)(7.570,0.523)(7.641,0.504)(7.711,0.485)(7.781,0.467)(7.852,0.450)(7.922,0.433)(7.992,0.416)(8.062,0.400)(8.133,0.384)(8.203,0.369)(8.273,0.355)(8.344,0.340)(8.414,0.327)(8.484,0.313)(8.555,0.301)(8.625,0.288)(8.695,0.276)(8.766,0.265)(8.836,0.254)(8.906,0.243)(8.977,0.233)};
\draw[magenta,very thick] plot coordinates {(2.016,0.001)(2.086,0.001)(2.156,0.002)(2.227,0.002)(2.297,0.003)(2.367,0.003)(2.438,0.004)(2.508,0.005)(2.578,0.007)(2.648,0.009)(2.719,0.011)(2.789,0.014)(2.859,0.018)(2.930,0.024)(3.000,0.031)(3.070,0.041)(3.141,0.054)(3.211,0.070)(3.281,0.091)(3.352,0.118)(3.422,0.151)(3.492,0.189)(3.562,0.235)(3.633,0.286)(3.703,0.344)(3.773,0.406)(3.844,0.472)(3.914,0.541)(3.984,0.610)(4.055,0.677)(4.125,0.743)(4.195,0.803)(4.266,0.857)(4.336,0.904)(4.406,0.942)(4.477,0.971)(4.547,0.990)(4.617,0.999)(4.688,0.998)(4.758,0.988)(4.828,0.968)(4.898,0.939)(4.969,0.903)(5.039,0.861)(5.109,0.812)(5.180,0.759)(5.250,0.701)(5.320,0.641)(5.391,0.579)(5.461,0.515)(5.531,0.451)(5.602,0.387)(5.672,0.324)(5.742,0.263)(5.812,0.203)(5.883,0.145)(5.953,0.090)(6.023,0.037)(6.094,-0.013)(6.164,-0.059)(6.234,-0.103)(6.305,-0.144)(6.375,-0.181)(6.445,-0.215)(6.516,-0.247)(6.586,-0.275)(6.656,-0.300)(6.727,-0.323)(6.797,-0.343)(6.867,-0.361)(6.938,-0.376)(7.008,-0.389)(7.078,-0.399)(7.148,-0.408)(7.219,-0.415)(7.289,-0.420)(7.359,-0.424)(7.430,-0.426)(7.500,-0.427)(7.570,-0.427)(7.641,-0.425)(7.711,-0.423)(7.781,-0.419)(7.852,-0.415)(7.922,-0.410)(7.992,-0.405)(8.062,-0.398)(8.133,-0.392)(8.203,-0.385)(8.273,-0.377)(8.344,-0.370)(8.414,-0.362)(8.484,-0.353)(8.555,-0.345)(8.625,-0.337)(8.695,-0.328)(8.766,-0.319)(8.836,-0.311)(8.906,-0.302)(8.977,-0.293)};
\node[blue] at (7.9,.7){\small plane};
\node[magenta] at (3,.7){\small $R=1$ mm};
\end{tikzpicture}

\smallskip

{\footnotesize Heat pulses for 3.86 mm along the trigonal axis, with 3 collisions per $\mu$s.}
\end{center}

For a small heater, and for small rates, what matters is the phonons which fly exactly along the axis. These can be found from the elastic constants, and {\tt rays.py} finds that, for the 3.86 mm along the trigonal axis, the slow transverse phonons arrive after 3.70 or 3.78 $\mu$s, depending on their wave vectors, which are tilted by $16^\circ$ or $21^\circ$. The arrival time measured at the lowest temperatures is about 3.74 $\mu$s. Along the binary axis, the 3 phonons whose wave vector is along the axis should arrive after 3.43, 5.45 and 9.82 $\mu$s, while the 3 peaks in \cite{ndy} are at about 4.0, 5.6 and 9.1 $\mu$s, so here the agreement is less good.

The losses change the shape of the pulses. For $R=1$ mm, $\gamma_N=3$ and $\gamma_R=0$ the temperature after the pulse goes down to $-43\%$ of the maximum, while for $\gamma_R=0.5$ there is no cold part at all, but a long tail, of $13\%$ of the maximum at 10 $\mu$s. The reason is that the amplitude of second sound decreases as $e^{-\gamma_Rt/2}$, when $\gamma_R$ is much smaller than $\gamma_N$, and the heat which is lost by the wave stays behind, and diffuses.

\section{Back to the experiment}

We can go back now to the measurements in section 1. We first need the rates of the collisions. As explained in section 3, at low temperatures the phonons are described by the elastic constants, and then, by scaling, the collisions of 3 phonons conserving the momentum have a rate of the form $T^5$ times a function of $\omega/T$. So, in our model with a single rate we will take, with $T$ in K:
$$\gamma_N=A\left(\frac{T}{3}\right)^5$$

Regarding the losses, these can be estimated from the thermal conductivity. Indeed, this is the heat capacity multiplied by the diffusivity $\alpha$ from Theorem 6.3, so we have:
$$\kappa=C\left(\frac{c(e)^2}{\gamma_R}+\frac{w(e)^2-c(e)^2}{\gamma_N+\gamma_R}\right)$$

The first conductivity in section 1, which is 86 W/cmK at 3.5 K, gives $\gamma_R=0.12$ $\mu$s$^{-1}$. The second one, which is 11.8 W/cmK at 4.5 K, for a thinner crystal, gives $\gamma_R=2.1$ $\mu$s$^{-1}$, including the losses on the walls, which are of at most about 0.5 $\mu$s$^{-1}$. Thus the losses inside the crystal grow very quickly with the temperature, as expected for the umklapp collisions, and in agreement with this we take:
$$\gamma_U=0.45\,\exp\left(-40\left(\frac{1}{T}-\frac{1}{4}\right)\right)$$

This is 0.02, 0.11, 0.45 and 1.37 $\mu$s$^{-1}$ at 3, 3.5, 4 and 4.5 K, as computed by {\tt conductivity.py}. A crystal can have as well other losses, due to its walls and defects, and we will take $\gamma_R=\gamma_U+\gamma_0$, with $\gamma_0$ not depending on the temperature, but depending on the crystal.

We start with the trigonal axis, by assuming $R=2$ mm. The parameters that we can choose are $A$ and $\gamma_0$, and then a fixed difference of time between the 2 pictures in \cite{ndy}, and a factor for each of the 3 pulses, at 3.37, 3.67 and 4.04 K. We minimize a combination of the errors for the 24 arrival times, and for these 3 pulses, and we obtain $A=0.83$ and $\gamma_0=0.58$ $\mu$s$^{-1}$, with a difference of time of 0.37 $\mu$s. Here are the arrival times, computed by {\tt final.py}:

\begin{center}
\begin{tikzpicture}[xscale=3.4,yscale=1.75]
\draw[->] (1.2,3.3)--(4.45,3.3) node[right]{\small K};
\draw[->] (1.2,3.3)--(1.2,6.6) node[above]{\small $\mu$s};
\foreach \x in {1.5,2,2.5,3,3.5,4} \draw (\x,3.34)--(\x,3.26) node[below]{\small \x};
\foreach \y in {4,5,6} \draw (1.22,\y)--(1.18,\y) node[left]{\small \y};
\draw[dashed] (1.2,6.16)--(4.3,6.16) node[right]{\small $L/c$};
\draw[magenta,very thick] plot coordinates {(1.400,3.800)(1.450,3.803)(1.500,3.807)(1.550,3.810)(1.600,3.815)(1.650,3.819)(1.700,3.824)(1.750,3.830)(1.800,3.837)(1.850,3.845)(1.900,3.853)(1.950,3.863)(2.000,3.874)(2.050,3.886)(2.100,3.900)(2.150,3.916)(2.200,3.935)(2.250,3.955)(2.300,3.978)(2.350,4.004)(2.400,4.032)(2.450,4.063)(2.500,4.097)(2.550,4.134)(2.600,4.172)(2.650,4.214)(2.700,4.257)(2.750,4.300)(2.800,4.345)(2.850,4.391)(2.900,4.438)(2.950,4.487)(3.000,4.536)(3.050,4.586)(3.100,4.636)(3.150,4.687)(3.200,4.739)(3.250,4.792)(3.300,4.846)(3.350,4.900)(3.400,4.957)(3.450,5.015)(3.500,5.074)(3.550,5.134)(3.600,5.197)(3.650,5.263)(3.700,5.335)(3.750,5.409)(3.800,5.489)(3.850,5.576)(3.900,5.672)(3.950,5.786)(4.000,5.916)};
\foreach \x/\y in {1.41/3.73,1.54/3.73,1.76/3.75,1.96/3.83,2.08/3.86,2.14/3.88,2.26/3.98,2.42/4.15,2.56/4.28,2.69/4.39,2.76/4.40,2.89/4.51,2.94/4.54,3.10/4.63,3.18/4.67,3.21/4.70,3.25/4.75,3.32/4.84,3.35/4.82,3.40/4.85,3.54/5.08,3.67/5.44,3.90/5.63,4.03/5.95} \fill (\x,\y) circle(.022 and .042);
\end{tikzpicture}

\smallskip

{\footnotesize The arrival times from 1972, and the computed ones, along the trigonal axis, for $R=2$ mm.}
\end{center}

The root mean square error is 0.08 $\mu$s, and the biggest error is 0.16 $\mu$s. Here are the pulses, with the points being from \cite{ndy}, and with the maximum of each measured pulse being 1:

\begin{center}
\begin{tikzpicture}[xscale=1.25,yscale=1.7]
\draw[->] (2.3,0)--(10.8,0) node[right]{\small $\mu$s};
\foreach \x in {3,4,5,6,7,8,9,10} \draw (\x,.03)--(\x,-.03) node[below]{\small \x};
\draw[magenta,very thick] plot coordinates {(2.517,0.000)(2.610,0.001)(2.703,0.001)(2.797,0.001)(2.890,0.002)(2.983,0.002)(3.077,0.003)(3.170,0.004)(3.263,0.006)(3.357,0.009)(3.450,0.012)(3.543,0.017)(3.637,0.024)(3.730,0.033)(3.823,0.045)(3.917,0.062)(4.010,0.083)(4.103,0.110)(4.197,0.143)(4.290,0.181)(4.383,0.225)(4.477,0.275)(4.570,0.330)(4.663,0.388)(4.757,0.449)(4.850,0.511)(4.943,0.574)(5.037,0.635)(5.130,0.694)(5.223,0.750)(5.317,0.801)(5.410,0.848)(5.503,0.890)(5.597,0.927)(5.690,0.958)(5.783,0.985)(5.877,1.006)(5.970,1.023)(6.063,1.036)(6.157,1.045)(6.250,1.051)(6.343,1.054)(6.437,1.054)(6.530,1.052)(6.623,1.049)(6.717,1.044)(6.810,1.038)(6.903,1.031)(6.997,1.024)(7.090,1.016)(7.183,1.007)(7.277,0.999)(7.370,0.990)(7.463,0.982)(7.557,0.973)(7.650,0.965)(7.743,0.957)(7.837,0.949)(7.930,0.941)(8.023,0.934)(8.117,0.927)(8.210,0.919)(8.303,0.913)(8.397,0.906)(8.490,0.899)(8.583,0.893)(8.677,0.887)(8.770,0.881)(8.863,0.875)(8.957,0.869)(9.050,0.864)(9.143,0.858)(9.237,0.853)(9.330,0.848)(9.423,0.842)(9.517,0.837)(9.610,0.832)(9.703,0.827)(9.797,0.822)(9.890,0.818)(9.983,0.813)(10.077,0.808)(10.170,0.803)(10.263,0.799)(10.357,0.794)};
\foreach \x/\y in {4.13/0.007,4.29/0.076,4.46/0.210,4.62/0.395,4.78/0.578,4.94/0.705,5.10/0.777,5.26/0.826,5.42/0.864,5.58/0.893,5.75/0.917,5.91/0.933,6.07/0.938,6.23/0.938,6.39/0.951,6.55/0.942,6.71/0.933,6.88/0.935,7.04/0.926,7.20/0.922,7.36/0.915,7.52/0.906,7.68/0.900,7.84/0.893,8.00/0.902,8.17/0.882,8.33/0.902,8.49/0.902,8.65/0.906,8.81/0.924,8.97/0.924,9.13/0.933,9.29/0.938,9.46/0.946,9.62/0.951,9.78/0.960,9.94/0.969,10.10/0.975,10.26/0.991,10.42/1.000} \fill (\x,\y) circle(.04 and .026);
\node at (11.1,.95){\small 4.04 K};
\begin{scope}[yshift=1.25cm]
\draw[magenta,very thick] plot coordinates {(2.517,0.004)(2.610,0.005)(2.703,0.006)(2.797,0.008)(2.890,0.010)(2.983,0.013)(3.077,0.017)(3.170,0.022)(3.263,0.029)(3.357,0.038)(3.450,0.051)(3.543,0.069)(3.637,0.091)(3.730,0.120)(3.823,0.156)(3.917,0.199)(4.010,0.248)(4.103,0.304)(4.197,0.365)(4.290,0.430)(4.383,0.498)(4.477,0.566)(4.570,0.634)(4.663,0.700)(4.757,0.762)(4.850,0.819)(4.943,0.870)(5.037,0.915)(5.130,0.953)(5.223,0.984)(5.317,1.009)(5.410,1.027)(5.503,1.039)(5.597,1.045)(5.690,1.046)(5.783,1.042)(5.877,1.035)(5.970,1.024)(6.063,1.010)(6.157,0.994)(6.250,0.977)(6.343,0.958)(6.437,0.939)(6.530,0.919)(6.623,0.898)(6.717,0.878)(6.810,0.858)(6.903,0.838)(6.997,0.819)(7.090,0.800)(7.183,0.782)(7.277,0.765)(7.370,0.749)(7.463,0.733)(7.557,0.718)(7.650,0.704)(7.743,0.690)(7.837,0.677)(7.930,0.665)(8.023,0.653)(8.117,0.642)(8.210,0.632)(8.303,0.622)(8.397,0.613)(8.490,0.604)(8.583,0.595)(8.677,0.587)(8.770,0.579)(8.863,0.572)(8.957,0.565)(9.050,0.558)(9.143,0.551)(9.237,0.545)(9.330,0.539)(9.423,0.533)(9.517,0.528)(9.610,0.522)(9.703,0.517)(9.797,0.512)(9.890,0.507)(9.983,0.502)(10.077,0.497)(10.170,0.493)(10.263,0.488)(10.357,0.484)};
\foreach \x/\y in {4.03/0.032,4.19/0.041,4.35/0.210,4.52/0.405,4.68/0.574,4.84/0.720,5.00/0.831,5.16/0.904,5.32/0.957,5.48/0.991,5.65/1.000,5.81/0.991,5.97/0.975,6.13/0.964,6.29/0.929,6.45/0.913,6.61/0.886,6.77/0.868,6.94/0.843,7.10/0.825,7.26/0.800,7.42/0.770,7.58/0.756,7.74/0.754,7.90/0.747,8.06/0.733,8.23/0.720,8.39/0.706,8.55/0.702,8.71/0.690,8.87/0.692,9.03/0.692,9.19/0.672,9.35/0.670,9.52/0.661,9.68/0.651,9.84/0.656,10.00/0.640} \fill (\x,\y) circle(.04 and .026);
\node at (11.1,.6){\small 3.67 K};
\end{scope}
\begin{scope}[yshift=2.5cm]
\draw[magenta,very thick] plot coordinates {(2.517,0.010)(2.610,0.012)(2.703,0.014)(2.797,0.016)(2.890,0.020)(2.983,0.024)(3.077,0.030)(3.170,0.039)(3.263,0.051)(3.357,0.068)(3.450,0.090)(3.543,0.118)(3.637,0.152)(3.730,0.192)(3.823,0.237)(3.917,0.287)(4.010,0.341)(4.103,0.396)(4.197,0.451)(4.290,0.505)(4.383,0.557)(4.477,0.605)(4.570,0.649)(4.663,0.687)(4.757,0.720)(4.850,0.747)(4.943,0.768)(5.037,0.784)(5.130,0.794)(5.223,0.800)(5.317,0.801)(5.410,0.798)(5.503,0.792)(5.597,0.782)(5.690,0.771)(5.783,0.757)(5.877,0.742)(5.970,0.725)(6.063,0.708)(6.157,0.691)(6.250,0.673)(6.343,0.655)(6.437,0.637)(6.530,0.620)(6.623,0.603)(6.717,0.586)(6.810,0.570)(6.903,0.555)(6.997,0.540)(7.090,0.526)(7.183,0.513)(7.277,0.500)(7.370,0.488)(7.463,0.477)(7.557,0.466)(7.650,0.455)(7.743,0.446)(7.837,0.436)(7.930,0.428)(8.023,0.419)(8.117,0.411)(8.210,0.404)(8.303,0.397)(8.397,0.390)(8.490,0.384)(8.583,0.378)(8.677,0.372)(8.770,0.366)(8.863,0.361)(8.957,0.356)(9.050,0.351)(9.143,0.346)(9.237,0.342)(9.330,0.337)(9.423,0.333)(9.517,0.329)(9.610,0.325)(9.703,0.322)(9.797,0.318)(9.890,0.314)(9.983,0.311)(10.077,0.308)(10.170,0.304)(10.263,0.301)(10.357,0.298)};
\foreach \x/\y in {3.43/0.008,3.59/0.067,3.75/0.222,3.91/0.376,4.07/0.515,4.23/0.648,4.40/0.778,4.56/0.887,4.72/0.972,4.88/1.000,5.04/0.996,5.20/0.954,5.36/0.893,5.52/0.838,5.69/0.780,5.85/0.719,6.01/0.661,6.17/0.612,6.33/0.564,6.49/0.521,6.65/0.481,6.81/0.442,6.98/0.410,7.14/0.384,7.30/0.360,7.46/0.354,7.62/0.341,7.78/0.317,7.94/0.285,8.10/0.285,8.27/0.275,8.43/0.251,8.59/0.255,8.75/0.269,8.91/0.251,9.07/0.240,9.23/0.234,9.40/0.234} \fill (\x,\y) circle(.04 and .026);
\node at (11.1,.3){\small 3.37 K};
\end{scope}
\end{tikzpicture}

\smallskip

{\footnotesize The pulses from 1972, and the computed ones, along the trigonal axis, for $R=2$ mm.}
\end{center}

The root mean square errors here are of $10$--$13\%$ of the maximum, with the biggest differences, of $20$--$30\%$, being on the steep front. We can see how second sound disappears between 3.4 K and 4 K. At 4.04 K both pulses are almost flat after the front, with the computed one slowly decreasing, and with the measured one slowly increasing, and here the model is not good enough. The difference can come from the diffusion, or from the background mentioned in section 1.

Let us see now how much this depends on our choices. With $\gamma_N$ growing as $T^m$, and with the same $\gamma_U$, we can fit again $A$, $\gamma_0$ and the difference of time. The program {\tt hypotheses.py} finds the following root mean square errors, for the 24 arrival times, in $\mu$s:
\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
&$m=3$&$m=4$&$m=5$\\
\hline
$R=1$ mm&0.10&0.08&0.10\\
\hline
$R=2$ mm&0.12&0.07&0.08\\
\hline
\end{tabular}
\end{center}

Thus $T^4$ and $T^5$ are both possible, and so are both values of $R$. For $R=1$ mm and $m=5$ the parameters become $A=1.24$ and $\gamma_0=0.78$ $\mu$s$^{-1}$. If we give up on the conductivity, and look for the best $\gamma_U$ too, then the error goes down to 0.06 $\mu$s, with the program {\tt joint.py} finding $m=2.3$, but the losses obtained in this way at 3.5 K are 5 or 6 times bigger than the ones from \cite{kre}. So, the arrival times alone do not determine the exponent of $T$.

The second crystal, with 9.06 mm along the binary axis, was not used so far, and so it gives a test. We keep $R=2$ mm and $A=0.83$, and there is nothing to be adjusted, except for $\gamma_0$, which depends on the crystal. Here are the arrival times, in $\mu$s, also computed by {\tt final.py}, and the measured ones:
\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
&3 K&3.3 K&3.48 K\\
\hline
measured&10.0&10.7&11.0\\
\hline
computed, $\gamma_0=0$&9.93&10.40&10.78\\
\hline
computed, $\gamma_0=0.15$&10.09&10.62&11.03\\
\hline
\end{tabular}
\end{center}

The agreement is up to $3\%$, and with the parameters for $R=1$ mm, and with $\gamma_0=0$, we obtain 10.1, 10.7 and 11.0 $\mu$s, which is good too. The limit here is $L/c=13.79$ $\mu$s, so these pulses are far from it. Here are the computed pulses, for $\gamma_0=0.15$:

\begin{center}
\begin{tikzpicture}[xscale=.85,yscale=1.3]
\draw[->] (2.3,0)--(14.6,0) node[right]{\small $\mu$s};
\foreach \x in {4,6,8,10,12,14} \draw (\x,.04)--(\x,-.04) node[below]{\small \x};
\draw[magenta,very thick] plot coordinates {(2.514,-0.000)(2.609,-0.000)(2.703,-0.000)(2.797,-0.000)(2.891,-0.000)(2.986,-0.000)(3.080,0.000)(3.174,0.000)(3.269,0.000)(3.363,0.001)(3.457,0.001)(3.551,0.001)(3.646,0.001)(3.740,0.002)(3.834,0.002)(3.929,0.002)(4.023,0.002)(4.117,0.002)(4.211,0.003)(4.306,0.003)(4.400,0.003)(4.494,0.004)(4.589,0.004)(4.683,0.005)(4.777,0.005)(4.871,0.006)(4.966,0.007)(5.060,0.007)(5.154,0.008)(5.249,0.009)(5.343,0.010)(5.437,0.012)(5.531,0.013)(5.626,0.015)(5.720,0.017)(5.814,0.019)(5.909,0.021)(6.003,0.024)(6.097,0.027)(6.191,0.030)(6.286,0.034)(6.380,0.038)(6.474,0.043)(6.569,0.048)(6.663,0.054)(6.757,0.061)(6.851,0.068)(6.946,0.076)(7.040,0.085)(7.134,0.094)(7.229,0.105)(7.323,0.116)(7.417,0.129)(7.511,0.143)(7.606,0.157)(7.700,0.173)(7.794,0.191)(7.889,0.209)(7.983,0.229)(8.077,0.250)(8.171,0.272)(8.266,0.296)(8.360,0.321)(8.454,0.347)(8.549,0.374)(8.643,0.403)(8.737,0.432)(8.831,0.463)(8.926,0.494)(9.020,0.526)(9.114,0.558)(9.209,0.591)(9.303,0.624)(9.397,0.657)(9.491,0.689)(9.586,0.721)(9.680,0.753)(9.774,0.783)(9.869,0.812)(9.963,0.839)(10.057,0.865)(10.151,0.889)(10.246,0.911)(10.340,0.931)(10.434,0.948)(10.529,0.963)(10.623,0.975)(10.717,0.985)(10.811,0.993)(10.906,0.998)(11.000,1.000)(11.094,1.000)(11.189,0.997)(11.283,0.992)(11.377,0.985)(11.471,0.977)(11.566,0.966)(11.660,0.953)(11.754,0.939)(11.849,0.924)(11.943,0.907)(12.037,0.889)(12.131,0.870)(12.226,0.850)(12.320,0.830)(12.414,0.809)(12.509,0.788)(12.603,0.766)(12.697,0.744)(12.791,0.723)(12.886,0.701)(12.980,0.679)(13.074,0.657)(13.169,0.636)(13.263,0.615)(13.357,0.594)(13.451,0.574)(13.546,0.554)(13.640,0.535)(13.734,0.516)(13.829,0.498)(13.923,0.480)};
\node at (14.9,.55){\small 3.48 K};
\begin{scope}[yshift=1.4cm]
\draw[magenta,very thick] plot coordinates {(2.514,-0.000)(2.609,-0.000)(2.703,-0.000)(2.797,-0.000)(2.891,0.000)(2.986,0.001)(3.080,0.003)(3.174,0.006)(3.269,0.011)(3.363,0.018)(3.457,0.023)(3.551,0.027)(3.646,0.028)(3.740,0.026)(3.834,0.025)(3.929,0.024)(4.023,0.024)(4.117,0.025)(4.211,0.026)(4.306,0.028)(4.400,0.029)(4.494,0.031)(4.589,0.033)(4.683,0.035)(4.777,0.037)(4.871,0.040)(4.966,0.044)(5.060,0.050)(5.154,0.057)(5.249,0.067)(5.343,0.079)(5.437,0.091)(5.531,0.102)(5.626,0.112)(5.720,0.122)(5.814,0.132)(5.909,0.143)(6.003,0.155)(6.097,0.168)(6.191,0.182)(6.286,0.197)(6.380,0.212)(6.474,0.228)(6.569,0.245)(6.663,0.263)(6.757,0.281)(6.851,0.300)(6.946,0.319)(7.040,0.339)(7.134,0.360)(7.229,0.381)(7.323,0.403)(7.417,0.426)(7.511,0.449)(7.606,0.472)(7.700,0.496)(7.794,0.521)(7.889,0.546)(7.983,0.571)(8.077,0.597)(8.171,0.623)(8.266,0.649)(8.360,0.675)(8.454,0.701)(8.549,0.727)(8.643,0.753)(8.737,0.778)(8.831,0.803)(8.926,0.828)(9.020,0.851)(9.114,0.873)(9.209,0.894)(9.303,0.914)(9.397,0.932)(9.491,0.948)(9.586,0.963)(9.680,0.975)(9.774,0.985)(9.869,0.992)(9.963,0.997)(10.057,1.000)(10.151,1.000)(10.246,0.997)(10.340,0.991)(10.434,0.984)(10.529,0.973)(10.623,0.961)(10.717,0.947)(10.811,0.930)(10.906,0.913)(11.000,0.893)(11.094,0.873)(11.189,0.852)(11.283,0.829)(11.377,0.806)(11.471,0.783)(11.566,0.759)(11.660,0.736)(11.754,0.712)(11.849,0.688)(11.943,0.664)(12.037,0.641)(12.131,0.618)(12.226,0.595)(12.320,0.573)(12.414,0.551)(12.509,0.529)(12.603,0.509)(12.697,0.488)(12.791,0.469)(12.886,0.449)(12.980,0.431)(13.074,0.413)(13.169,0.396)(13.263,0.379)(13.357,0.363)(13.451,0.348)(13.546,0.333)(13.640,0.319)(13.734,0.305)(13.829,0.292)(13.923,0.279)};
\node at (14.9,.35){\small 3 K};
\end{scope}
\begin{scope}[yshift=2.8cm]
\draw[blue,thick] plot coordinates {(2.514,-0.000)(2.609,0.000)(2.703,0.000)(2.797,0.001)(2.891,0.004)(2.986,0.012)(3.080,0.033)(3.174,0.073)(3.269,0.134)(3.363,0.202)(3.457,0.253)(3.551,0.268)(3.646,0.244)(3.740,0.198)(3.834,0.150)(3.929,0.113)(4.023,0.091)(4.117,0.080)(4.211,0.075)(4.306,0.073)(4.400,0.073)(4.494,0.075)(4.589,0.076)(4.683,0.080)(4.777,0.088)(4.871,0.110)(4.966,0.160)(5.060,0.258)(5.154,0.413)(5.249,0.610)(5.343,0.805)(5.437,0.945)(5.531,1.000)(5.626,0.978)(5.720,0.916)(5.814,0.849)(5.909,0.798)(6.003,0.765)(6.097,0.744)(6.191,0.731)(6.286,0.720)(6.380,0.711)(6.474,0.703)(6.569,0.695)(6.663,0.688)(6.757,0.682)(6.851,0.676)(6.946,0.671)(7.040,0.667)(7.134,0.662)(7.229,0.658)(7.323,0.654)(7.417,0.652)(7.511,0.651)(7.606,0.652)(7.700,0.654)(7.794,0.656)(7.889,0.659)(7.983,0.662)(8.077,0.666)(8.171,0.670)(8.266,0.675)(8.360,0.682)(8.454,0.688)(8.549,0.695)(8.643,0.701)(8.737,0.707)(8.831,0.713)(8.926,0.719)(9.020,0.724)(9.114,0.729)(9.209,0.734)(9.303,0.740)(9.397,0.749)(9.491,0.763)(9.586,0.782)(9.680,0.802)(9.774,0.818)(9.869,0.826)(9.963,0.821)(10.057,0.804)(10.151,0.778)(10.246,0.748)(10.340,0.717)(10.434,0.689)(10.529,0.664)(10.623,0.640)(10.717,0.619)(10.811,0.598)(10.906,0.577)(11.000,0.557)(11.094,0.538)(11.189,0.520)(11.283,0.504)(11.377,0.488)(11.471,0.475)(11.566,0.462)(11.660,0.449)(11.754,0.438)(11.849,0.426)(11.943,0.415)(12.037,0.403)(12.131,0.392)(12.226,0.381)(12.320,0.370)(12.414,0.360)(12.509,0.349)(12.603,0.339)(12.697,0.330)(12.791,0.321)(12.886,0.312)(12.980,0.305)(13.074,0.298)(13.169,0.292)(13.263,0.286)(13.357,0.280)(13.451,0.275)(13.546,0.270)(13.640,0.265)(13.734,0.260)(13.829,0.256)(13.923,0.251)};
\node at (14.9,.3){\small 2.1 K};
\end{scope}
\begin{scope}[yshift=4.2cm]
\draw[blue,thick] plot coordinates {(2.514,-0.000)(2.609,0.000)(2.703,0.000)(2.797,0.001)(2.891,0.004)(2.986,0.012)(3.080,0.031)(3.174,0.069)(3.269,0.126)(3.363,0.190)(3.457,0.236)(3.551,0.245)(3.646,0.217)(3.740,0.168)(3.834,0.118)(3.929,0.080)(4.023,0.057)(4.117,0.044)(4.211,0.038)(4.306,0.036)(4.400,0.036)(4.494,0.036)(4.589,0.037)(4.683,0.039)(4.777,0.047)(4.871,0.071)(4.966,0.127)(5.060,0.237)(5.154,0.411)(5.249,0.627)(5.343,0.834)(5.437,0.969)(5.531,0.998)(5.626,0.937)(5.720,0.831)(5.814,0.724)(5.909,0.641)(6.003,0.582)(6.097,0.540)(6.191,0.509)(6.286,0.482)(6.380,0.458)(6.474,0.437)(6.569,0.418)(6.663,0.401)(6.757,0.386)(6.851,0.372)(6.946,0.361)(7.040,0.350)(7.134,0.341)(7.229,0.332)(7.323,0.324)(7.417,0.318)(7.511,0.314)(7.606,0.312)(7.700,0.310)(7.794,0.309)(7.889,0.308)(7.983,0.307)(8.077,0.306)(8.171,0.306)(8.266,0.307)(8.360,0.309)(8.454,0.312)(8.549,0.314)(8.643,0.316)(8.737,0.318)(8.831,0.319)(8.926,0.320)(9.020,0.321)(9.114,0.321)(9.209,0.323)(9.303,0.327)(9.397,0.339)(9.491,0.360)(9.586,0.392)(9.680,0.428)(9.774,0.459)(9.869,0.477)(9.963,0.474)(10.057,0.453)(10.151,0.421)(10.246,0.385)(10.340,0.355)(10.434,0.331)(10.529,0.313)(10.623,0.301)(10.717,0.292)(10.811,0.283)(10.906,0.275)(11.000,0.266)(11.094,0.258)(11.189,0.251)(11.283,0.246)(11.377,0.243)(11.471,0.240)(11.566,0.239)(11.660,0.238)(11.754,0.236)(11.849,0.234)(11.943,0.232)(12.037,0.229)(12.131,0.225)(12.226,0.221)(12.320,0.216)(12.414,0.210)(12.509,0.203)(12.603,0.196)(12.697,0.189)(12.791,0.183)(12.886,0.178)(12.980,0.174)(13.074,0.170)(13.169,0.168)(13.263,0.166)(13.357,0.164)(13.451,0.163)(13.546,0.162)(13.640,0.161)(13.734,0.159)(13.829,0.158)(13.923,0.156)};
\node at (14.9,.2){\small 1.3 K};
\end{scope}
\end{tikzpicture}

\smallskip

{\footnotesize Computed heat pulses in bismuth, for 9.06 mm along the binary axis, and $R=2$ mm.}
\end{center}

This is similar to the picture in \cite{ndy}. At 1.3 K we have the 3 types of phonons, whose arrival times are 3.5, 5.5 and 9.9 $\mu$s, while in \cite{ndy} they are about 4.0, 5.6 and 9.1 $\mu$s, and at 3 K there is a single pulse, which becomes later when the temperature increases.

Let us discuss now what is less clear. The constant loss $\gamma_0=0.58$ in the first crystal is too big for being due to the walls, unless this crystal is very thin, and such a loss is not possible in the second crystal, where the maximum at 3 K would move to 13.5 $\mu$s. So, the first crystal should have more defects than the second one. With this loss, at 3 K we have $\gamma_N/\gamma_R=1.4$, and the momentum is lost about 3.7 times on the way, so along the trigonal axis we are not at all in the situation of Theorem 8.2, where there are no losses, and the numerical solution is really needed. Also, at 1.38 K the measured pulse has only a small tail, of $4\%$, so the losses should be smaller there. A part of the tails can come from the background mentioned in \cite{ndy}. We have checked as well that mirrors as side walls, which are possible in {\tt losses.py}, produce tails too, but do not replace $\gamma_0$.

Regarding $\gamma_N$, at 3 K we have $\gamma_N/\gamma_U\simeq50$, in agreement with \cite{mar}, where the normal collisions are found to dominate the umklapp ones by a factor above 10. On the other hand, the rate found in \cite{ndy} at 3 K, for a plane wave, is 3.64 $\mu$s$^{-1}$, and the estimates from \cite{kmd}, coming from the conductivity, are still bigger, by a factor of about 7. We do not have an explanation for this difference, but we should have in mind that a single rate $\gamma_N$ is a strong simplification, because the phonons of low energy collide less. In conclusion:

\begin{enumerate}
\item The fact that second sound in bismuth is almost the same in all the directions is explained by the formula of Maris, and it is a property of the elastic constants.

\item The speed 780 m/s reported in 1972 is too big for being the limit speed of second sound, which should be between 626 m/s and 657 m/s.

\item The arrival times measured along 2 axes are compatible with these speeds, for a heater and a thermometer having a few mm, because this makes the pulses arrive early.
\end{enumerate}

Here (1) and (2) are consequences of the theory, and of the elastic constants. Regarding (3), there is no freedom for the speed of second sound in our computation, because it is determined by the velocities of the phonons, which are seen in the free flight. However, the measurements do not reach the limit, because second sound disappears before, so they cannot be regarded as a direct measurement of this speed. The situation is similar for sodium fluoride. There the speed measured in \cite{jwm} did not level off at the theoretical value, when the temperature increases, and the recent computations of Zeng and Dong \cite{zdo}, with the true collisions, give pulses which are still slower than the measured ones, by $7$--$10\%$. They also find that the speed of the pulse decreases with the length of the crystal, as in our case. We have the following question:

\begin{question}
For crystals of bismuth of different lengths, at the same temperature, and with the same small heater, do the arrival times satisfy $t_L=L/c-a\sqrt{L}$, with $c$ being $626$ m/s along the trigonal axis, and $657$ m/s along the binary axis?
\end{question}

This would measure the speed of second sound without knowing the rate of the collisions. With 2 crystals having the same direction, and the same collisions, we can eliminate $a$, and Theorem 9.1 gives
$$c\simeq\frac{L_2-\sqrt{L_1L_2}}{t_2-t_1\sqrt{L_2/L_1}}$$
while for a very wide heater, by Theorem 8.2, the simpler formula $c\simeq(L_2-L_1)/(t_2-t_1)$ is the good one. The lengths should be quite different, because otherwise the errors for the times are multiplied by a big factor. Here is what we obtain from the computed pulses, by using {\tt fit.py}, along the trigonal axis, for $R=1$ mm and with 3.6 collisions per $\mu$s, when the arrival times for 3.86, 7.72 and 11.58 mm are 4.77, 10.19 and 15.84 $\mu$s:
\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
&3.86 and 7.72 mm&3.86 and 11.58 mm&7.72 and 11.58 mm\\
\hline
$(L_2-L_1)/(t_2-t_1)$&0.712&0.697&0.683\\
\hline
with the square roots&0.657&0.646&0.632\\
\hline
\end{tabular}
\end{center}

The speeds are in km/s, the true one is 0.626, and by using only the first crystal we would find $L/t=0.809$. Here are the 3 computed arrival times, and the formula in Theorem 9.1, which has no free parameter here, although the heater is not a point:

\begin{center}
\begin{tikzpicture}[xscale=.75,yscale=.23]
\draw[->] (0,0)--(13.6,0) node[right]{\small mm};
\draw[->] (0,0)--(0,21) node[above]{\small $\mu$s};
\foreach \x in {2,4,6,8,10,12} \draw (\x,.3)--(\x,-.3) node[below]{\small \x};
\foreach \y in {5,10,15,20} \draw (.1,\y)--(-.1,\y) node[left]{\small \y};
\draw[dashed] (0,0)--(12.8,20.43) node[right]{\small $L/c$};
\draw[magenta,very thick] plot coordinates {(1.0,0.83)(1.5,1.45)(2.0,2.11)(2.5,2.78)(3.0,3.46)(4.0,4.85)(5.0,6.27)(6.0,7.70)(7.0,9.14)(8.0,10.60)(9.0,12.06)(10.0,13.54)(11.0,15.01)(12.0,16.50)(12.8,17.69)};
\node[magenta] at (12.3,11.5){\small Theorem 9.1};
\foreach \x/\y in {3.86/4.771,7.72/10.189,11.58/15.841} \fill (\x,\y) circle(.1 and .33);
\end{tikzpicture}

\smallskip

{\footnotesize Arrival times along the trigonal axis, for several lengths, with $R=1$ mm and 3.6 collisions per $\mu$s.}
\end{center}

 For a plane heater, and the first 2 lengths, {\tt lengths.py} finds the speed 0.630, by using the simpler formula. The collisions which destroy the momentum act in the opposite way, because for the diffusion the arrival time is quadratic in $L$. By Theorem 6.3 what we need is a temperature where $(1-\rho)\gamma L/c$ is small, and where $\gamma L/c$ is large, and so a crystal having much less losses than the first one from 1972.

\begin{question}
Can the heat pulses in bismuth be computed with the true collisions, and does this explain the constant loss of momentum in the first crystal, and the difference between our rate and the one coming from the conductivity?
\end{question}

There are several things which are missing from our model. The rates depend on the energy, on the branch and on the direction, and the electrons and the holes, which are few, scatter the longitudinal phonons, as explained in \cite{ndy}. The heater and the thermometer could be also of different sizes, and they could reflect the phonons. In what regards the math, the main problem is to have an analogue of the theorems in sections 7--9 in the presence of losses, with an arrival time which is exact when both $\gamma_NL/c$ and $\gamma_RL/c$ are of order 1, as in the experiment.

\end{document}